\documentclass[11pt,a4paper,twoside,reqno]{amsart}
\usepackage[a4paper,textwidth=152mm,textheight=239mm,centering,headheight=15pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\DeclareMicrotypeSet[expansion]{bodytext}{encoding=T1,family={rm*,sf*},size={normalsize,small}}
\UseMicrotypeSet[expansion]{bodytext}
\usepackage{mathtools,amssymb,booktabs}
\usepackage{enumitem,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[font=small,labelfont=sc,labelsep=period,margin=5mm]{caption}
\usepackage[hyperfootnotes=false]{hyperref}
\definecolor{ink}{RGB}{26,52,72}
\definecolor{accent}{RGB}{0,97,99}
\definecolor{rust}{RGB}{164,65,35}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,
pdftitle={Schinzel's factorization conjecture},
pdfauthor={Khai-Hoan Nguyen-Dang},bookmarksnumbered=true,
pdfsubject={Factorization of Laurent polynomials over number fields}}
\let\keyword\keywords
\NewCommandCopy{\amsemail}{\email}
\renewcommand{\email}[2][]{\amsemail[#1]{\href{mailto:#2}{#2}}}

\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3.1ex plus -.8ex minus -.2ex}{1.5ex plus .2ex}%
  {\centering\normalfont\large\scshape}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
  {-2.7ex plus -.7ex minus -.2ex}{1.05ex plus .2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}%
  {1.6ex plus .5ex minus .2ex}{-.65em}{\normalfont\itshape}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{principal}{Theorem}
\newtheorem*{wittinput}{Witt vanishing in two steps}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}\newcommand{\C}{\mathbb C}
\newcommand{\OO}{\mathcal O}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\N}{\operatorname{N}}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{https://doi.org/#1}}}}
\setlist{itemsep=2pt,topsep=4pt,parsep=1pt,leftmargin=1.8em}
\setlist[enumerate,1]{label=\textup{(\roman*)}}
\allowdisplaybreaks[2]
\begin{document}
\title[Schinzel's factorization conjecture]{Schinzel's factorization conjecture}

\author{Khai-Hoan Nguyen-Dang}
\address{Morningside Center of Mathematics, Chinese Academy of Sciences,
Beijing 100190, China}
\email{khaihoann@gmail.com}
\urladdr{\href{https://orcid.org/0000-0002-6765-811X}{0000-0002-6765-811X}}

\date{}
\keyword{Schinzel's conjecture, lacunary polynomials, irreducibility, toric Bertini theorem, discriminants, Witt vectors}

\begin{abstract}
Let $F$ be an irreducible Laurent polynomial over a number field.
We prove Schinzel's conjecture on the factorization of
$F(T^{a_1},\ldots,T^{a_n})$, including the reciprocal case. More precisely, outside finitely many rational hyperplanes in the space of exponents, one obtains all the irreducible factors left after removing roots of unity by first factoring $F$ on one of finitely many isogenies of the torus. Moreover, when the Newton polytope has full dimension at least two, the second invariant factor of the lattice generated by its vertex differences gives a modulus for choosing the isogeny. The proof compares two estimates for the discriminant of a single factor. An asymmetric height inequality derived from Witt vanishing controls the critical values of auxiliary curves. We use it to show that tame ramification alone brings the discriminant close to Mahler's upper bound. Evaluation determinants on cyclic covers of a plane curve then force the factor to account for almost the entire degree.
A polynomial bound in the toric Bertini theorem allows us to choose one plane section for all the covers.
\end{abstract}

\maketitle
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\abovedisplayshortskip}{2pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
{\small\tableofcontents}

\section{Introduction}\label{sp:intro}

Consider the reciprocal polynomials
\[
 P_m(T)=T^m(T^2-5T+5)+(5T^2-5T+1),\qquad m\ge 3 .
\]
For odd $m$ there is always a factor $T+1$. Other factors
are harder to predict. For instance,
\[
             P_3(T)=(T+1)(T^2-3T+1)^2 .
\]
One can raise a natural question: \textit{is the noncyclotomic part of $P_m$ irreducible for all sufficiently large $m$?}

Note that the two blocks of coefficients in $P_m$ are reversals of one another. This makes the usual first step in studying sparse polynomials uninformative here. A reciprocal factor divides the gcd of the polynomial and its reciprocal, and in our example
the gcd is $P_m$ itself.

Schinzel's conjecture asks us to go back to the polynomial
$Y(X^2-5X+5)+(5X^2-5X+1)$ before putting $X=T$, $Y=T^m$.
One must allow a finite choice of monomial substitutions even
at this stage. For example, $Y-(1+X)^2$ is irreducible, but
$T^m-(1+T)^2$ splits for every even $m\ge4$. Factoring
$Y^2-(1+X)^2$ first accounts for all these splittings at once.

\newpage
\subsection{Schinzel's conjecture}

Let $K$ be a number field. We regard Laurent polynomials over
$K$ up to multiplication by a unit, that is, by a nonzero
scalar times a monomial. For an integral $n\times k$ matrix
$M$ and $X=(X_1,\ldots,X_k)^t$ put
\[
 (X^M)_i=\prod_{j=1}^k X_j^{M_{ij}},\qquad
 F_M(X)=F(X^M),\qquad (F_U)_B=F_{UB}.
\]
In particular $T^a=(T^{a_1},\ldots,T^{a_n})$ for a column $a$,
and $F_a(T)=F(T^a)$. For a character we write
$X^v=\prod_jX_j^{v_j}$, with one exponent per variable.
A nonsingular square matrix defines an isogeny of the torus.

For a nonzero Laurent polynomial $P$, denote by $P^\circ$
the quotient by all its geometric factors $X^v-\zeta$, with
their multiplicities, where $X^v$ is a monomial with primitive
exponent vector $v$ and $\zeta$ is a root of unity. These
\emph{torsion factors} form a Galois-stable collection. Over
$\Q$ this operation removes precisely the cyclotomic factors
$\Phi_j(X^v)$. Write
\[
 \nu(M)=\min\{\|v\|_\infty:0\ne v\in\Z^n,\ v^tM=0\},
       \qquad \min\varnothing=+\infty .
\]
Requiring $\nu(a)$ to be sufficiently large amounts to excluding
finitely many rational hyperplanes through the origin. For instance,
$\nu(k(1,m)^t)=m$ for all $m\ge1$ and $k\in\Z\setminus\{0\}$.

We say that $F$ has \emph{full affine rank} if its Newton polytope
$\mathcal P$, the convex hull of its exponents, has dimension $n$.
In this case let $d_1\mid\cdots\mid d_n$ be the positive Smith
invariants of the lattice generated by differences of vertices
of $\mathcal P$. Thus in a suitable basis of $\Z^n$ this lattice
is $d_1\Z\oplus\cdots\oplus d_n\Z$.

\begin{principal}\label{sp:main}
Let $F\in K[X_1^{\pm1},\ldots,X_n^{\pm1}]$ be irreducible with
$F^\circ=F$. There is a finite set $\mathcal U$ of nonsingular
integral $n\times n$ matrices with the following property.

For every $a\in\Z^n$ with $\nu(a)$ sufficiently large, $F_a\ne0$
and there exist $U\in\mathcal U$ and $b\in\Z^n$ with $a=Ub$
such that the irreducible factorization $F_U=J_1\cdots J_r$
over $K$ induces the irreducible factorization
\[
                     F_a^\circ=\prod_{i=1}^r J_i(T^b)^\circ
                       \qquad\text{over }K .
\]
Every factor on the right is a nonunit, and no two are associates.

Moreover, if $F$ has full affine rank $n\ge2$, we may take for $U$ a
basis matrix of the lattice
\begin{equation}\label{intro:lattice}
                         \Z a+e\Z^n,\qquad e=d_2 .
\end{equation}
\end{principal}

For $K=\Q$ the first assertion is Schinzel's conjecture
\cite{Sch65} in the formulation of Amoroso and Sombra
\cite[Conjecture~2.1]{AS}. The pullback $F_U$ is squarefree
because the isogeny is \'etale. Removing torsion after specialization
is essential. For instance, $X+Y-2$ remains irreducible under
every isogeny, but $T+T^m-2$ vanishes at $1$ \cite[Example~2.2]{AS}.

In \eqref{intro:lattice} we choose one basis for each lattice,
so $U$ depends only on $a\bmod e$. In particular, when $d_2=1$
the conclusion is simply that $F_a^\circ$ is irreducible.
The proof gives no practical bound for the exceptional hyperplanes.

For the opening example write $F=YA+A^*$ with $A=X^2-5X+5$ and
$A^*=5X^2-5X+1$. The Newton polygon is a $2$ by $1$ rectangle,
so $d_1=1$, $d_2=2$. The polynomials $A(X^2)$ and $A^*(X^2)$
are coprime, and $-A^*(X^2)/A(X^2)$ has simple poles. It cannot
be a square in $\C(X)$. Thus $F(X^2,Y^2)$ is irreducible over $\C$.
Since $2\Z^2\subset U\Z^2$, a splitting of $F_U$ would persist
on this cover. As $\nu((1,m)^t)=m$, the answer to the opening
question is yes.

In forthcoming work we use Theorem~\ref{sp:main} to establish
the irreducibility conjecture of Chidambaram, Min\'a\v c, Nguyen and T\^an
\cite[Conjecture~6.9]{CMNT} on principal Fekete polynomials
for all but finitely many pairs of distinct odd primes.

\subsection{The reciprocal case}

The question has its origins in the arithmetic of trinomials.
Selmer \cite{Sel} proved that $T^n-T-1$ is irreducible for $n\ge2$.
For $n>m>0$, the work of Ljunggren \cite[Theorem~3]{Lju} and
Tverberg \cite{Tve} shows that the noncyclotomic part of
$T^n\pm T^m\pm1$ is either a unit or irreducible. These results
also cover the exceptional directions excluded by a general theorem.

Two questions from Schinzel's 1965 paper \cite{Sch65} concern
the points $\alpha^a$ with $\alpha$ nonzero and not a root of
unity. If two fixed coprime polynomials vanish at such a point,
must $a$ satisfy a short integral relation? For a single
irreducible polynomial the question is quite different. How many
Galois orbits do the corresponding $\alpha$ form?

\paragraph{Common roots.}
Schinzel formulated the first question in \cite[p.~3]{Sch65}
and proved the assertion for $n\le3$ in
\cite[Theorem~1]{SchX}. Bombieri and Zannier proved it in
general, as explained in Zannier's appendix to \cite{Sch2}.
See also \cite[Theorem~BZ]{SchXII} and the intersection theorem
of Bombieri, Masser and Zannier \cite[Theorem~1.6]{BMZ}.
Amoroso, Andriamandratomanana and Simon \cite[Theorem~1.2]{AAS}
gave a new proof with an explicit bound for the length of the
relation in terms of the degrees and heights of the equations.
For applications to multiple roots of sparse polynomials see
Amoroso, Sombra and Zannier \cite[Theorem~1.1]{ASZ}.

\paragraph{The factorization problem.}
Over $\Q$ Schinzel settled the factorization problem for $n=1$
in \cite{Sch65}. His work on the nonreciprocal part
\cite{Sch,SchX,SchXII} gives the conjecture when $F$
is not associated to $F(X^{-1})$, where inversion is
coordinatewise. See \cite[\S6.2]{Sch2} and the discussion after
\cite[Example~2.2]{AS}. For Lemma~1 of the original argument
\cite{Sch}, see the subsequent note of Schinzel and W\'ojcik
\cite{SW}. The link with the first question is easy
to see. Every reciprocal factor of $F_a$ divides both $F_a(T)$
and $F_a(T^{-1})$. If the two original polynomials are coprime,
the common-root theorem leaves only torsion roots in this gcd
for large $\nu(a)$. For reciprocal $F$ the gcd is the whole
specialization. Even knowing that every factor is reciprocal
would leave the number of factors undetermined.

Schinzel returned to this difficulty in \cite[Theorem~4]{SchXII}.
For specializations that are nonreciprocal after removal of
the monomial factor, he characterized reducibility of the
noncyclotomic part by membership and nonmembership in finitely
many lattices of exponents. In the paragraph following that theorem
\cite[p.~276]{SchXII} he asked for a corresponding criterion
without the restriction and over an arbitrary number field.
In Theorem~\ref{sp:main} we determine the full factorization
away from the exceptional hyperplanes.

For polynomials with a large gap between two fixed blocks of
coefficients, see Sawin, Shusterman and Stoll
\cite[Theorem~1.2 and Corollary~1.3]{SSS} and Filaseta, Li,
Patane and Skabelund \cite{FLPS}. The family $P_m$ is of
Salem--Boyd type \cite{Boyd,Hironaka,Salem}. Its two blocks are
reciprocals of one another, and the polynomial $T^2-5T+5$ has
two roots outside the unit circle.

\paragraph{Exceptional directions.}
For fixed nonzero integers $c_0,\ldots,c_s$, $s\ge2$,
Schinzel \cite{SchVII} proved that
\[
                c_0+c_1T^{a_1}+\cdots+c_sT^{a_s}
\]
has irreducible noncyclotomic part for almost all tuples
$0<a_1<\cdots<a_s\le N$ as $N\to\infty$.
In fact, at most $O_c(N^{\lfloor(s+1)/2\rfloor})$ tuples
give a reducible noncyclotomic part \cite[Corollary~2]{SchXII}.
For coefficients in $\{0,1\}$ see also Filaseta and Kalogirou
\cite{FK}. The distinction between these density results and a theorem for
a fixed $F$ matters even in the opening example. Among the
exponents of $P_m$ there is always the relation $1+m-(m+1)=0$.
A theorem excluding finitely many hyperplanes in this larger
exponent space could therefore miss the whole family. In the
two variables $X,Y$ the shortest relation has length $m$.

Even the quotient of $T^m-1$ by $T-1$ has $m$ terms. Theorem~\ref{sp:main}
specifies a factor by a fixed equation and a substitution,
followed by removal of torsion. For the algorithmic problem
of finding factors of bounded degree see Lenstra \cite{Lenstra},
Avenda\~no, Krick and Sombra \cite{AKS}, Kaltofen and Koiran
\cite{KK} and Grenet \cite{Grenet}. For irreducibility tests
and the nonreciprocal part see \cite{Fil,FGS}. A different
finiteness question of Schinzel concerns composition. Zannier
\cite[Theorem~1]{Zan08} showed that for nonconstant complex
polynomials $g,h$ the number of terms of $h$ is bounded in
terms of the number of terms of $g(h)$ alone.

\paragraph{The function field case.}
Schinzel \cite{Sch90} studied an analogue of Hilbert
irreducibility for monomial substitutions. Over $\C(z)$,
Amoroso and Sombra \cite[Theorem~2.4]{AS} proved the counterpart
of Theorem~\ref{sp:main} with the constant part removed, using
the toric Bertini theorems of Zannier \cite{Zan} and Fuchs,
Mantova and Zannier \cite{FMZ}. For a polynomial monic in $z$
the distinction is particularly clear. After substituting
monomials in the remaining variables one still has a cover
defined by $z$. Substituting in \emph{all} variables leaves
only finitely many points. Our proof recovers a cover by
first passing to a two-dimensional torus.

\subsection{Outline of the proof}

Suppose for the moment that $K=\Q$ and that $F$ has full
affine rank $n\ge2$. For a given direction $a$ a splitting of
$F_U$ can affect $F_a$ whenever $a\in U\Z^n$. Let us assume
that $F_U$ is irreducible for every such nonsingular $U$. The
main task is to deduce that $F_a^\circ$ is irreducible as soon
as $\nu(a)$ is large enough.

Let $a$ be primitive, put $N=\|a\|_\infty$ and let $H$ be a
primitive integral irreducible factor of $F_a^\circ$, normalized
to have nonzero constant term. Write $d=\deg H$ and let $\alpha$
be a root. The arithmetic part of the proof gives
\begin{equation}\label{intro:disc}
  d\log N-O_F(d\log\log N)
     \le \log|\operatorname{Disc}\Q(\alpha)|
     \le \log|\disc H| .
\end{equation}
On the other hand, Mahler's inequality \cite{Mahler64} gives
$\log|\disc H|\le d\log d+O_F(d)$, since the Mahler measure
of $H$ is bounded by the sum of the absolute coefficients of
a primitive integral representative of $F$. If $d$ is half the
degree of the specialization, then $\log d=\log N+O_F(1)$.
The two estimates agree to first order even in this case.

\paragraph{The lower bound.}
Put $D_a=\sum a_i X_i\partial_{X_i}$. The chain rule gives
$D_a F(\alpha^a)=\alpha F_a'(\alpha)$. Omit one of the
character equations defining the line in the torus. On the
resulting surface $F=0$ cuts out a curve, and the omitted
character $S$ gives a function on the curve. We recover the
roots of $F_a$ on the fibre $S=1$.

A small derivative brings a root close to a critical point of
$S$. At a good prime where the critical value meets $1$ to
order one, the roots which coalesce form a single Eisenstein
factor. Their contribution to the derivative is accounted for
by tame ramification in the root field. To treat higher orders
of contact, together with close approaches at infinity,
we prove the asymmetric height inequality \eqref{jet:main}
in Section~\ref{sec:witt} using Witt vanishing \cite{AAC,Sernau}. The critical values
can have large degrees, so the dependence on the field is
important. Section~\ref{mv:section} combines these local
estimates by the product formula, separately for each orbit.

\paragraph{The role of the covers.}
On a suitable two-dimensional section the line has equation
$y=x^B$. Each branch of the curve gives roots close in argument
to the grid $2\pi k/B$. A factor selects a subset of the indices
on each branch. The cyclic cover $y=x^{B\bmod q}z^q$ separates
these indices according to $k\bmod q$. If the cover is
irreducible, it supplies independent rows of an evaluation
determinant. A discriminant as large as in \eqref{intro:disc}
forces the determinant to be large and thus bounds the
logarithmic energy on each residue class.

The estimate for one cover is strongest at frequencies close
to a multiple of $B/q$. As $q$ varies, the same frequency
receives contributions from many covers. Their sum gives a
logarithmic gain. Parseval's identity then forces a factor
satisfying the lower bound to contain almost the entire grid. This is the content of Theorem~\ref{mx:th}
in Section~\ref{mx:sec}. A proper
factorization would have a factor of at most half the degree.

\paragraph{From the plane to the torus.}
We need a single plane for a growing number of covers.
In Section~\ref{eff:sec} we prove a polynomial bound in toric
Bertini by comparing intersection numbers on a blown-up
surface with orders of contact along the discriminant curve.
In Section~\ref{eff:liftsec} simultaneous approximation supplies
the plane when $\nu(a)\ge N^\rho$ for some fixed $\rho>0$.

There is no such hypothesis in Theorem~\ref{sp:main}.
If some relations are short, we retain them and work in the
intermediate torus they define. The main point of the induction
in Section~\ref{tw:sec} is that a splitting on this torus can be
tested on a different line. A congruence preserves the required
irreducibility on covers, and avoiding finitely many narrow strips
ensures that every factor survives. The same section treats
nonprimitive directions and the passage to a number field.
The final step uses \eqref{intro:lattice} to reduce the general
case to the irreducibility assumption at the start of the proof.
\subsection{Organization}

The proof of Theorem~\ref{sp:main} occupies the remainder of the
paper. Sections~\ref{sec:witt} and~\ref{mv:section} are devoted
to the arithmetic part of the argument. In Section~\ref{sec:witt}
we deduce from Witt vanishing an asymmetric height inequality,
with particular attention to its dependence on the degree and
discriminant of the ground field. We apply this inequality in
Section~\ref{mv:section} to study the ramification in the field
generated by a single root and to establish the discriminant
lower bound of Theorem~\ref{mv:main}.

Section~\ref{mx:sec} contains the analytic part of the proof.
There we show that, under suitable irreducibility assumptions
on a family of cyclic covers of a plane curve, a factor whose
discriminant is sufficiently large must account for almost
the entire degree of the specialization. The next two sections
supply the geometric input needed to apply this result.
In Section~\ref{eff:sec} we prove a version of the toric Bertini
theorem with a polynomial bound on the exceptional subtori.
In Section~\ref{eff:liftsec} we combine this bound with
simultaneous Diophantine approximation to construct a single
two-dimensional section for which all the required cyclic
covers are irreducible.

Finally, in Section~\ref{tw:sec} we bring these arguments
together. A descending induction on the rank of intermediate
tori allows us to dispense with any prescribed rate of growth
of $\nu(a)$. We then pass from irreducibility to factorization
and complete the proof of Theorem~\ref{sp:main}, including
the explicit choice of isogenies in \eqref{intro:lattice}.

\noindent\emph{Use of artificial intelligence.}
The author used ChatGPT (OpenAI) to develop and revise mathematical arguments, check calculations, locate references and figures.

\section{An asymmetric height estimate}\label{sec:witt}

The arithmetic question that arises in the proof is the following.
If $x$ is a product of high powers of algebraic numbers of small
height, how much of the height of $x-1$ is accounted for by the
\emph{distinct} primes dividing it? We shall need an estimate in
which the field containing these numbers is allowed to vary.

In this section $F$ denotes a number field of degree $d$. Absolute
values extend those of $\Q$, and $\langle\,\cdot\,\rangle$ denotes
summation over the places $v$ with weights $[F_v:\Q_v]/d$.
Write $\log^+ t=\max(0,\log t)$ and put
\[
 h(x)=\langle\log^+|x|_v\rangle,\qquad
 \delta_F=\frac1d\log|\operatorname{Disc}F|,\qquad
 \mathcal L=1+\log d .
\]
Thus $h$ is the absolute logarithmic height \cite[Ch.~1]{BG}.
For $x\in F^\times$ define
\[
 \rho_F(x)=\frac1d\sum_{\ord_{\mathcal P}x\ne0}\log\N\mathcal P ,
 \qquad
 \mathcal E_F(x)=h(x-1)-
              \frac1d\sum_{\ord_{\mathcal P}(x-1)>0}\log\N\mathcal P
                 \quad(x\ne1).
\]
The sums are over finite primes. By the product formula
$\mathcal E_F(x)$ measures the excess multiplicity at the zeros
of $x-1$ together with the proximity of $x$ to $1$ at infinity.

\begin{theorem}\label{jet:asym}
There is an absolute constant $C_*\ge 3$ such that for every
number field $F$, every $x\in F\setminus\{0,1\}$ and every integer $R\ge4$,
\begin{equation}\label{jet:main}
 \mathcal E_F(x)\ll \frac{h(x)}{R}
       +R^3\rho_F(x)+R^{C_*}\big(\mathcal L^{C_*}+\delta_F\big).
\end{equation}
The implied constant is absolute.
\end{theorem}

For a monomial $x=\prod r_i^{a_i}$ we have $\rho_F(x)\le\sum\rho_F(r_i)$,
independently of the exponents. This is why we can allow a loss
at $0$ and $\infty$ in exchange for a good estimate at $1$.
Section~\ref{mv:section} takes $R$ to be a power of a logarithm.
The dependence on this parameter is crucial. The uniform
$abc$ estimate in \cite{Sernau} with coefficient $1+1/R$ on
the radical has an error doubly exponential in $R$. The other
estimate there, with coefficient $2+1/R$, has better dependence
on the field but loses too much at $1$.

We adapt the changes of variables and the elimination argument
used for these two estimates in \cite{AAC,Sernau}. We can keep
the Witt vectors of length two because only the contact with
$1$ has to be measured precisely. At $0$ and $\infty$ we
allow an error proportional to $R^3$ times the radical there.
The freedom this gives in the choice of the auxiliary polynomial
will appear as a strip of monomials in Section~\ref{jet:elimination}.

\subsection{Four local expressions for one number}\label{fm:chartsec}

Write $h=h(x)$, $\rho=\rho_F(x)$, $E=\mathcal E_F(x)$ and set
\[
              B=R^2,\qquad D=B-1,\qquad K=2B .
\]
We shall write $x=c+U^kw$ at each place, with $|U|_v,|w|_v\le1$.
The four choices, which we call charts, use a single auxiliary
number $u\in F^\times$. The last column specifies a multiplier
$\lambda=U^\nu$ in each chart.
\[
 \begin{array}{c|rrrr}
          & c & k & U & \nu\\ \hline
       0  & 0 & 0 & 1 & 0\\
       +  & 0 & K & u & -DK+B\\
       -  & 0 &-K & u & B(K+1)\\
       1  & 1 & 2 & u & -R
 \end{array}
\]
The middle rows are chosen so that the main term in
$\log|\lambda|_v$ is $-D\log|x|_v$. It disappears on summation.
The last row makes the sum large when $x$ has high contact with $1$.

\begin{lemma}\label{fm:charts}
One can choose $u$ with $h(u)\ll h+\mathcal L+\delta_F$ and
a chart at each place with $|U|_v,|w|_v\le1$ such that
\begin{equation}\label{fm:mean}
       \langle\log|\lambda|_v\rangle
        \ge \tfrac12 R E-2 h-10BK(1+\rho).
\end{equation}
\end{lemma}

\begin{proof}
Write $s=-\log|U|_v$. Let $L=-\log |x|_v$ and $J=\max(0,-\log|x-1|_v)$.
Put $\sigma=(\log p)/e_v$ at a finite place above $p$ of
ramification index $e_v$, and $\sigma=0$ at infinity.
The product formula gives
\[
 \langle L\rangle=0,\quad \langle |L|\rangle=2h,\quad
 \langle (J-\sigma)_+\rangle=E,\quad
 \langle\sigma\mathbf 1_{L\ne0}\rangle=\rho,
\]
where $a_+=\max(a,0)$.

At finite places prescribe $s$ by rounding down or up to the
nearest multiple of $\sigma$ as indicated.
\[
\begin{array}{c|ccc}
       & L>0 & L<0 & L=0\\ \hline
 \text{row} & + & - & 1\\
 s & \lfloor L/K\rfloor_\sigma & \lceil -L/K\rceil_\sigma
     & \lfloor J/2\rfloor_\sigma
\end{array}
\]
If $s=0$, take row $0$ instead. At an infinite place with $J>2$,
take row $1$ and $J/2-1<s\le J/2$. Here $|L|\le1$.
For $J\le2$ use row $+$ with $L/K-1<s\le L/K$ if $L>K$,
and row $-$ with $-L/K<s\le-L/K+1$ if $L<0$.
Use row $0$ elsewhere. In each case $s\ge0$ and
$-\log|x-c|_v\ge ks$, as required.

The local estimate is
\begin{align*}
 \nu s\ \le\ &-DL+(-L)_++\frac{B}{K}|L|
             -\frac R2(J-\sigma)_+\\
             &\quad+10BK\big(\sigma\mathbf 1_{L\ne0}
                                 +\mathbf 1_{v\mid\infty}\big).
\end{align*}
In fact for rows $+$ and $-$, taking $s=|L|/K$ gives exactly
the first three terms on the right. At finite places with $L\ne0$
we have $J=0$, and rounding costs at most $B(K+1)\sigma$.
At finite places with $L=0$ we have $2s\ge J-\sigma$. At infinity the rounding loss
is at most $B(K+1)$ in the middle rows. The last term also
covers the error in row $1$, where $|L|\le1$ and $2s>J-2$,
and the unused range $0\le L\le K$, $J\le2$.
Since $\langle(-L)_+\rangle=h$ and $K=2B$, averaging and using $\log|\lambda|_v=-\nu s$ gives
\eqref{fm:mean}.

It remains to realize these local choices with a single $u$.
At a finite place with $s>0$ we must prescribe the exact
order $s/\sigma$. Let $I$ be the product of these primes raised
to the respective powers $s/\sigma+1$. At infinity let $t_v$ be
the left endpoint of the prescribed interval, or zero in row $0$.
Set $t_v=0$ at finite places. Since $s\le |L|+J$ at finite
places, $t_v\le|L|+J$ at infinity and
$\langle J\rangle=h(x-1)\le h+\log2$,
\[
 A_0=\frac{\log\N I}{d}\le2\langle |L|+J\rangle\le6h+2,
 \qquad T_0=\langle t_v\rangle\le3h+1.
\]

On $F\otimes_{\Q}\R$ use the Euclidean structure
$\Tr(z\bar w)$ and let $S$ multiply each archimedean factor by
$e^{t_v}$. The dual lattice of $SI$ is
$S^{-1}\overline{\mathcal D_F^{-1}I^{-1}}$, where $\mathcal D_F$
is the different and the bar acts by conjugation in each
complex component. Indeed $S$ is self-adjoint, and removing the
conjugation gives the usual trace pairing on fractional ideals.
Conjugation preserves all the component moduli. Each nonzero element of $\mathcal D_F^{-1}I^{-1}$ has
absolute norm at least $e^{-d(\delta_F+A_0)}$. By the
arithmetic--geometric mean inequality, the first minimum of the
dual lattice is at least $\sqrt d\,e^{-M}$, where
$M=\delta_F+A_0+T_0$. Banaszczyk's transference theorem
\cite[Theorem~2.2]{Ban} bounds the product of this minimum and the
covering radius of $SI$ by $d/2$. Thus every translate of
$SI$ has covering radius at most $\sqrt d\,e^M/2$.

Choose a rational prime $p_0\nmid\N I$ with
$p_0\ll1+\log\N I$. Such a prime exists by Chebyshev's estimate
$\sum_{p\le z}\log p\gg z$. Let $b$ be the least power of $p_0$
at least $16\sqrt d\,e^M$. By the Chinese remainder theorem there
is a coset of $I$ in $\OO_F$ whose members have exactly the desired
orders at the primes of $I$. Apply the covering radius bound to
its image under $S$, with target $2b/3$ in each factor. We obtain
a member $z$ with $|e^{t_v}z_v-2b/3|\le b/8$ at every infinite
place. Thus $u=z/b$ has the required finite orders and satisfies
$e^{-1}<e^{t_v}|u|_v<1$ at infinity. Row $0$ imposes no condition on
$u$. Finally
\[
 h(u)\le\log b\le\log(16\sqrt d)+M+\log p_0
                  \ll h+\mathcal L+\delta_F .\qedhere
\]
\end{proof}

\subsection{A polynomial consequence of Witt vanishing}\label{ff:bridge}

Lemma~\ref{fm:charts} gives a lower bound for the mean of
$\log|\lambda|_v$. To bound it from above we will construct a
polynomial in two variables over a field of large positive
characteristic. We explain first why such a polynomial can
give an inequality over a number field.

For a prime $\ell$ put $\mathbf k=\overline{\F}_\ell$. Let $S$
be a commutative $\mathbf k$-algebra. A length-two $\ell$-typical
Witt vector over $S$ has coordinates $(X,Z)$. The two ghost
polynomials are $X$ and $X^\ell+\ell Z$. Requiring both to
respect sums and products over the universal polynomial ring
over $\Z$, then reducing the resulting formulas modulo $\ell$,
gives the following operations on $W_2(S)$
\cite[\S5.9, (5.10)]{Haz}.
\begin{align*}
 (X,Z)+_W(T,V)&=(X+T,Z+V+C(X,T)),\\
 (X,Z)\cdot_W(T,V)&=(XT,X^\ell V+T^\ell Z),\\
 C(X,T)&=-\sum_{j=1}^{\ell-1}\frac1\ell\binom{\ell}{j}X^jT^{\ell-j}.
\end{align*}
The integer coefficients of $C$ are reduced modulo $\ell$.
Give the two coordinates of each vector weights $1,\ell$,
respectively, and write $\operatorname{wt}$ for weighted degree,
with $\operatorname{wt}0=-\infty$.

\paragraph{The external input.}
We use the Witt vanishing theorem of Alp\"oge and collaborators
\cite{AAC} in the form proved in \cite{Sernau}. We state the
special case needed here, with $R\ge4$ an integer as in
Theorem~\ref{jet:asym}. See \cite[\S\S7.2--7.4]{Outline} for
an account of the general construction and \cite{Sutherland}
for an independent check of the formal source.

Fix the two variables $x,u$, with $u$ invertible. A chart is
a list of functions $f_1,\ldots,f_r$ and a multiplier $\lambda$,
all given by integral polynomials in $x,u,u^{-1}$. A family
consists of finitely many charts with the same list length.
The length may be zero. At a point of $F\times F^\times$ we
may choose a chart at a place $v$ if every $|f_i|_v\le1$ and
$\lambda\ne0$. A choice at all places gives a multiplier
$\lambda_v$ at each place.

\begin{wittinput}[\cite{AAC,Sernau}]
Put $Y=R^{32}$ and $A=32^{18}$. Suppose that
\[
 H\ge R^A(\mathcal L^A+\delta_F),\qquad
                h(x),h(u)\le H .
\]
Consider two families $\mathcal F_1,\mathcal F_2$. Suppose
each defining polynomial has degree at most $Y$ and sum of
absolute coefficients at most $2^Y$, treating $u^{-1}$ as
a separate variable. Suppose also that
\[
 7+\sum_{i=1}^2\#\mathcal F_i\,(r_i+2)\le32 ,
\]
where $r_i$ is the list length in family $i$. Assume that
\emph{each} family admits a choice of charts at all places with
$\langle\log|\lambda_v|_v\rangle\ge H/Y^2$.

Then for arbitrarily large primes $\ell$ there exist a
$\mathbf k$-algebra $S$, a $\mathbf k$-algebra homomorphism
$\pi:S\to\mathbf k$, a point $(\mathbf x,\mathbf u)$ over
$W_2(S)$ with $\mathbf u$ invertible, and two sets
$\mathcal V_0,\mathcal V_1$ of pairs $(|\cdot|,t)$ with the
following properties.

\begin{enumerate}
\item Each $|\cdot|$ is a nonarchimedean multiplicative seminorm
on $S$ trivial on $\mathbf k$, and $t\ge0$. For this pair set
$\|\mathbf a\|=\max(|a_0|,|a_1|^{1/\ell})$. Then
$\mathbf x,\mathbf u,\mathbf u^{-1}$ have norm at most $e^t$.
\item Let $g\in S$ be the value of a polynomial over $\mathbf k$
of weight at most $Y^2\ell$ in the coordinates of these three
vectors. Fix $j\in\{0,1\}$. Suppose there is one family such
that for every pair in $\mathcal V_j$ and every chart in
that family,
\begin{equation}\label{ff:gate}
 |\lambda_0^\ell g|\le
      \max\big(\{1\}\cup\{\|\mathbf f_i\|:1\le i\le r\}\big)^{Y^2\ell}.
\end{equation}
Here $\mathbf f_i$ and $\boldsymbol\lambda$ are evaluated at
the Witt point. For $j=0$ the conclusion is
$|g|\le e^{-tY^2\ell}$ at every pair in $\mathcal V_1$.
For $j=1$ it is $\pi(g)=0$.
\end{enumerate}
\end{wittinput}

We specify how the normalizations in \cite{Sernau} give this
statement. We take the full ring of integers with unit ideal
as modulus, so the finite local conditions are integrality.
The archimedean chart weights and the two family parameters
are zero. The constant $7$ in the width counts two variables,
one inverse, two families and the constant summand $2$. For
Witt length and number of steps both equal to two, the range
estimate of \cite{Sernau} applies with width bound $32$,
size parameter $R$ and coefficient height bound zero. Indeed
$2+8\le32$, $2<32$, $R\ge2$ and $A=32^{18}$, giving precisely
the displayed lower bound on $H$.

Only the first two coordinates enter the tests, so we truncate
the Witt point to length two. In this length a degree bound
$Y^2$ means weight at most $Y^2\ell$. The second ghost component
of the multiplier is $\lambda_0^\ell$ in characteristic $\ell$.
With the chart weights zero the test in \cite{Sernau} requires
$|\lambda_0^\ell g|\le e^{r'Y^2\ell}$ for every $r'\ge0$
such that all chart norms are at most $e^{r'}$. Taking the
least such $r'$ gives \eqref{ff:gate}. Notice the order of
the quantifiers. The point and both sets of seminorms are fixed
before $g$ is chosen.

\paragraph{A polynomial criterion.}
We now return to the four rows of Section~\ref{fm:chartsec}.
For Witt vectors $\mathbf U=(U_0,U_1)$ and
$\mathbf w=(w_0,w_1)$ put
\[
       \mathbf z=(c,0)+_W\mathbf U^k\cdot_W\mathbf w .
\]
In row $0$ set $\mathbf U=(1,0)$. In the other rows we allow
$U_0^{-1}$ provisionally. The next lemma reduces the rest of
the height estimate to a calculation with polynomials.

\begin{lemma}\label{ff:wv}
Put $Y=R^{32}$ and $A=32^{18}$. Suppose
\[
 H\ge R^A(\mathcal L^A+\delta_F),\qquad
 H/Y^2\le h(x)\le H,\qquad h(u)\le H .
\]
Suppose that for every sufficiently large prime $\ell$ there is
an identity over $\mathbf k$
\begin{equation}\label{ff:identity}
  0\ne L(X)=\sum_i A_i(X,Z)G_i(X,Z),\qquad
          \operatorname{wt} A_i<Y^2\ell,\quad\operatorname{wt} G_i\le Y^2\ell ,
\end{equation}
where $L$ is independent of $Z$. Assume that in each of the four
charts, for every $i$,
\begin{equation}\label{ff:wvtest}
 U_0^{\ell\nu}G_i(z_0,z_1)
 \quad\text{is a polynomial in } U_0,U_1,w_0,w_1
 \text{ of weight at most }Y^2\ell .
\end{equation}
Then for every choice of charts with $|U|_v,|w|_v\le1$ one has
$\langle\log|\lambda|_v\rangle<H/Y^2$.
\end{lemma}

\begin{proof}
Suppose the mean is at least $H/Y^2$. Take as the first family
the four charts with functions $U,w=(x-c)U^{-k}$ and multiplier
$U^\nu$. In the second family take two empty lists with
multipliers $1$ and $x$. Choosing the larger in absolute value
at each place gives mean $h(x)\ge H/Y^2$. The width is
$7+4(2+2)+2(0+2)=27$. All degrees are at most $B(K+1)\le Y$,
and the sums of absolute coefficients are at most $2$.
Thus the two-step theorem applies.

Write $\mathbf x=(\xi_0,\xi_1)$ and choose one of the primes
supplied by the theorem large enough for \eqref{ff:identity}.
In the first family, at the Witt point, $\mathbf z=\mathbf x$
and $\lambda_0^\ell=U_0^{\ell\nu}$. By \eqref{ff:wvtest}
and the ultrametric inequality, each $g=G_i(\xi_0,\xi_1)$
satisfies \eqref{ff:gate} throughout $\mathcal V_0$.
Thus for every pair in $\mathcal V_1$ we have simultaneously
\[
 |G_i(\xi_0,\xi_1)|\le e^{-tY^2\ell},\qquad
 |A_i(\xi_0,\xi_1)|\le e^{t(Y^2\ell-1)}.
\]
If $|\xi_0|>1$ for such a pair, then $t>0$ and
\eqref{ff:identity} gives $|L(\xi_0)|\le e^{-t}<1$. This is
impossible, since the leading term has absolute value
$|\xi_0|^{\deg L}\ge1$ and dominates all the others.
Thus $|\xi_0|\le1$ throughout $\mathcal V_1$.
The second family now satisfies \eqref{ff:gate} on $\mathcal V_1$ with $g=1$,
since the two left sides are $1$ and $|\xi_0|^\ell$.
This gives the contradiction $\pi(1)=0$.
\end{proof}

\subsection{The auxiliary polynomial}\label{jet:elimination}

Fix a prime $\ell>(K+1)B$. We first construct a polynomial
satisfying \eqref{ff:wvtest}. We then differentiate it without
losing this property and eliminate the second Witt coordinate.

Write $\tau_c$ for Witt translation by $(c,0)$, $c=0,1$.
It does not increase the maximum weight for weights $1,\ell$.

We seek a nonzero polynomial $P\in\mathbf k[X,Z]$ supported on
\[
                  D\ell\le i+\ell j\le B\ell
                    \qquad (X^iZ^j)
\]
such that $P\circ\tau_1$ has no terms of weight below $(R+1)\ell$.
For $0\le j\le D$ there are $\ell+1$ choices of $i$, and
$Z^B$ contributes one more monomial. The dimension is therefore
$B(\ell+1)+1$. The vanishing condition imposes at most
$\sum_{j=0}^R(R+1-j)\ell=(R+1)(R+2)\ell/2<B\ell$
linear conditions, since $R\ge4$. This proves existence.

The width of the strip leaves one unit to spare in the pole
estimate at $0$, since $(-DK+B)+(K-1)D=B-D=1$.
At $1$ the corresponding margin is $(R+1)-R=1$.
We use these margins to differentiate before eliminating $Z$. Set
\[
        \partial=\partial_X-X^{\ell-1}\partial_Z,\qquad
        P_a=\partial^a P\quad(0\le a\le B).
\]
This derivation lowers weight by one. Since
$\partial_X C(X,c)=X^{\ell-1}-(X+c)^{\ell-1}$,
it commutes with $\tau_c^*$. All terms of $P_a\circ\tau_c$ have
weight at most $B\ell$ and at least $D\ell-a$ for $c=0$ or
$(R+1)\ell-a$ for $c=1$.

\begin{lemma}\label{jet:pole}
In the notation of Lemma~\ref{ff:wv}, $U_0^{\ell\nu}P_a(\mathbf z)$
is a polynomial in the coordinates of $\mathbf U,\mathbf w$
of weight at most $4B(K+2)\ell$, for $0\le a\le B$.
\end{lemma}

\begin{proof}
There is nothing to check in row $0$. In every other row
\[
 \mathbf U^k\cdot_W\mathbf w
 =\left(U_0^k w_0,\ 
        U_0^{k\ell}w_1+k U_0^{(k-1)\ell}U_1w_0^\ell\right),
\]
also for negative $k$, since $\mathbf U^{-1}=(U_0^{-1},-U_0^{-2\ell}U_1)$. Consider a monomial
$X^iZ^j$ of $P_a\circ\tau_c$, and write $t=(i+\ell j)/\ell$.
After substitution and multiplication each term is a scalar
multiple of
\[
 U_0^{\ell(\nu+kt-b)} U_1^b w_0^{i+\ell b}w_1^{j-b},
             \qquad 0\le b\le j\le t .
\]
The smallest possible exponent of $U_0$ is bounded below by
$\ell(\nu+(k-1)t)$. In row $+$,
\[
           \nu+(k-1)t\ge1-(K-1)a/\ell>0.
\]
In rows $-$ and $1$ the same expression is $(K+1)(B-t)\ge0$
and $t-R\ge1-a/\ell>0$, respectively. Thus no negative exponent
remains. The total weight is $\ell(\nu+(k+1)t)$, which gives
the asserted bound.
\end{proof}

\begin{lemma}\label{jet:elim}
There exist $A_a\in\mathbf k[X,Z]$ of weight at most $2B^2\ell$
such that
\[
          0\ne L(X)=\sum_{a=0}^B A_a P_a\in\mathbf k[X].
\]
\end{lemma}

\begin{proof}
In characteristic $\ell$, $\partial^\ell$ is a derivation.
It kills $X$ and sends $Z$ to $-(\ell-1)!=1$ by Wilson's theorem.
Hence $\partial^\ell=\partial_Z$.

Suppose that an irreducible $J\in\mathbf k[X,Z]$ of positive
$Z$-degree divides every $P_a$. Write $P=J^eM$ with $J\nmid M$.
Then $1\le e\le B<\ell$ and
\[
         0\equiv P_e\equiv e!(\partial J)^eM\pmod J.
\]
Thus $J\mid\partial J$, so $(J)$ is stable under $\partial$
and hence under $\partial_Z$. But $\partial_ZJ$ is nonzero
of smaller $Z$-degree since $1\le\deg_Z J\le B<\ell$. By Gauss's lemma
the $P_a$ therefore have no common divisor of positive degree in
$\mathbf k(X)[Z]$.

If $\deg_Z P=0$ take $L=P$. Otherwise choose a $\mathbf k$-linear
combination $Q$ of the $P_a$ coprime to $P$ in $\mathbf k(X)[Z]$.
Each irreducible divisor of $P$ to be avoided excludes a proper
linear subspace, and $\mathbf k$ is infinite. Take $L=\Res_Z(P,Q)$.
The Sylvester matrix has size at most $2B$ and its entries have
$X$-degree at most $B\ell$. The adjugate identity expresses $L$
as a combination of $P,Q$ with coefficients of $X$-degree at most
$(2B-1)B\ell$ and $Z$-degree below $B$. Their weights are thus
at most $(2B-1)B\ell+(B-1)\ell=(2B^2-1)\ell$, including when
$Q$ is constant in $Z$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{jet:asym}]
Take $C_*=32^{18}$. Since $\mathcal E_F(x)\le h+\log 2$,
we may suppose that $R$ is sufficiently large in absolute
terms and that $h\ge R^{C_*}(\mathcal L^{C_*}+\delta_F)$.
With $H=Rh$ the choice of $u$ from Lemma~\ref{fm:charts}
then satisfies $h(u)\le H$. Put $Y=R^{32}$ as before.
Lemmas~\ref{jet:pole} and~\ref{jet:elim} give \eqref{ff:wvtest}
and \eqref{ff:identity} with $G_a=P_a$, since
$4B(K+2),2B^2<Y^2$. As $H/Y^2\le h$, Lemma~\ref{ff:wv} gives
\[
 \tfrac12 R E-2h-10BK(1+\rho)
 \le\langle\log|\lambda|_v\rangle < H/Y^2\le h .
\]
Now $BK=2R^4$, so division by $R/2$ proves \eqref{jet:main}.
\end{proof}

\section{Ramification in an individual factor}\label{mv:section}

The discriminant of a product contains squares of resultants
between distinct factors. Thus even a precise formula for the
discriminant of the whole specialization gives little information
about one of its factors. We shall work in the field generated
by a single root and exhibit enough tame ramification there.

Write $T^u=(T^{u_1},\ldots,T^{u_s})$,
$X^b=\prod_jX_j^{b_j}$ and $D_u=\sum_j u_jX_j\partial/\partial X_j$.
Lengths in this section are Euclidean, except in the definition
of $\nu$.

\begin{theorem}\label{mv:main}
Let $F\in\Q[X_1^{\pm1},\ldots,X_s^{\pm1}]$ be irreducible of full
affine rank $s\ge2$. Let $u\in\Z^s$ be primitive, and set $N=\|u\|$.
For $\nu(u)$ sufficiently large, every nontorsion root
$\alpha\in\overline{\Q}^{\,\times}$ of $F(T^u)$ is simple.
With $K=\Q(\alpha)$ and $d=[K:\Q]$ we have
\[
 h(\alpha)\ll_F N^{-1},\qquad
 \frac1d\log|\operatorname{Disc}K|\ge\log N-O_F(\log\log N).
\]
\end{theorem}

Choose a primitive integral representative of $F$. Write
$P=T^{-m}F(T^u)$ with $m=\min_{b\in\operatorname{supp} F}b\cdot u$,
and put $R=D_uF$. The proof rests on the product formula for
\[
                 R(\alpha^u)=\alpha^{m+1}P'(\alpha).
\]
At infinity we expect the typical size of $R(\alpha^u)$ to be
$N$, the size of the coefficients introduced by differentiation.
At finite places we need to explain almost all its divisibility
by ramification in $K$. More precisely, summing over the $d$
conjugates of $\alpha$, we shall prove
\begin{align*}
 \sum_{\alpha}\log |R(\alpha^u)|
        &\ge d\log N-O_F(d\log\log N),\\
 \sum_{\alpha}\sum_{p\ {\rm prime}}-\log |R(\alpha^u)|_p
        &\le\log|\operatorname{Disc}K|+O_F(d\log\log N).
\end{align*}
The left sides agree by the product formula. For the two bounds
we use the same critical values, obtained by varying one of the
character equations of the monomial curve $T^u$.

\paragraph{An example.}
Take $F=1+X+Y$, $u=(1,n)$ and $n\ge2$. In the coordinates
$X=T$, $Y=T^nS$ the curve is the graph
\[
 S=-\frac{1+T}{T^n},\qquad
 T_r=-\frac{n}{n-1},\qquad
 S_r=(-1)^n\frac{(n-1)^{n-1}}{n^n},
\]
where $(T_r,S_r)$ is its unique critical point for projection to $S$.
The specialization is the fibre $S=1$. Taking the resultant of
$T^n+T+1$ with its derivative gives
$|\disc(T^n+T+1)|=n^n|1-S_r|$.
For $n=4$ we have $S_r-1=-229/256$. Modulo $229$ the fibre
has a double point at $T_r=-4/3$, and over $\Q_{229}$ the two
roots reducing to $T_r$ belong to one ramified quadratic factor.
To see this, translate by $T_r$ and lift the factorization by
Hensel's lemma. The quadratic factor has constant term of order
one and is Eisenstein. Figure~\ref{fig:critical} shows how
$\ord_{229}(S_r-1)=1$ leads to ramification of index two.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\footnotesize,>=Stealth,line cap=round]
\begin{scope}[x=1.87cm,y=.093cm]
\draw[ink!80,->] (-3.53,0)--(-.78,0) node[right] {$T$};
\draw[ink!80,->] (-3.5,-.5)--(-3.5,34) node[above] {$256S$};
\draw[rust,densely dashed] (-3.5,27)--(-1.3333333,27)--(-1.3333333,0);
\draw[accent,very thick,domain=-3.5:-1,samples=145,smooth,variable=\t]
 plot (\t,{-256*(1+\t)/(\t*\t*\t*\t)});
\foreach \i in {-3,-2,-1}
 \draw (\i,0)--++(0,-.85) node[below] {$\i$};
\node[left] at (-3.5,27) {$27$};
\node[below,inner sep=1.8pt,rust] at (-1.36,0) {$-\frac43$};
\fill[rust] (-1.333333,27) circle (2pt);
\node[above left,inner sep=3pt,rust] at (-1.333333,27) {$r$};
\node[ink] at (-2.32,-9.6) {Critical value over $\R$};
\end{scope}
\begin{scope}[shift={(2.1,0)},x=1.05cm,y=2.33cm]
\draw[ink!80,->] (-.12,0)--(4.55,0) node[right] {$i$};
\draw[ink!80,->] (0,-.04)--(0,1.35) node[above] {$\ord_{229}(c_i)$};
\draw[ink!40,densely dashed] (0,1)--(1,1)--(1,0);
\draw[accent,very thick] (0,1)--(2,0)--(4,0);
\foreach \i in {0,...,4} \node[below,inner sep=3pt] at (\i,0) {$\i$};
\foreach \x/\y in {0/1,1/1,2/0,3/0,4/0}
 \fill[rust] (\x,\y) circle(2pt);
\node[left] at (0,1) {$1$};
\node[accent,above right] at (1.13,.47) {slope $-\frac12$};
\node[ink] at (2,-.383) {Newton polygon at $229$};
\end{scope}
\end{tikzpicture}
\caption{For $n=4$ the maximum on the negative real branch is
$S_r=27/256$. On the right, $\sum c_iZ^i=(Z-4/3)^4+(Z-4/3)+1$.
The first two coefficients are $229/81$ and $-229/27$.
The segment of slope $-1/2$ accounts for the two roots
reducing to $T_r$ at $229$.}\label{fig:critical}
\end{figure}

\subsection{Heights and simplicity}

Fix a nontorsion root $\alpha$ of $P$ and let $H$ be its
primitive integral minimal polynomial. In the proof $N\to\infty$
as $\nu(u)\to\infty$, since $s\ge2$. Write
$F=\sum_{j=1}^t c_j X^{b_j}$, $a_j=b_j\cdot u$ and
$\beta=\alpha^u$. The $a_j$ are eventually distinct by the
hypothesis on $\nu(u)$, and their range is $\asymp_F N$
by full affine rank. We allow constants to depend on $F$
throughout this section.

No nonempty proper subsum $F_I$ of $F$ vanishes at $\beta$ for
large $\nu(u)$. Indeed $F_I$ is coprime to $F$. If $F$ divided $F_I$, the inclusion of Newton
polytopes and additivity of widths would force the quotient
to be a monomial times a scalar. This would preserve the number
of terms.
Coprimality persists over $\overline{\Q}$, since a common factor
would bring with it its Galois orbit. A common zero at $\alpha^u$
would therefore lie on a component of codimension at least two.
By the common-zero theorem of Bombieri and Zannier
\cite[Appendix]{Sch2}, in the form of Amoroso, Andriamandratomanana
and Simon \cite[Theorem~1.2]{AAS}, this bounds $\nu(u)$ in terms
of $F$ and $F_I$. There are only finitely many $I$.

We first show that
\begin{equation}\label{mv:size}
             h(\alpha)\ll N^{-1},\qquad d\gg N/(\log N)^3 .
\end{equation}
Split the exponents at a consecutive gap $\Delta\gg N$. Divide
the upper subsum at $\beta$ by $\alpha^{a_*}$, with $a_*$ its
least exponent. At a place $v$ the resulting nonzero number has
absolute value at most $C_v\max(1,|\alpha|_v)^{-\Delta}$,
using the lower subsum when $|\alpha|_v>1$. We may take $C_v=1$
at finite places and $C_v=\sum_j|c_j|$ otherwise.
Thus $\Delta h(\alpha)\le\log\sum_j|c_j|$ by the product formula.
Since $h(\alpha)>0$, Northcott's theorem gives $d\to\infty$.
For an algebraic integer, Dobrowolski's theorem
\cite[Theorem~1]{Dob} gives
$d h(\alpha)\gg(\log\log d/\log d)^3$. Otherwise the leading
coefficient of $H$ gives $d h(\alpha)\ge\log2$.
Since $d\le\deg P\ll N$, this proves \eqref{mv:size}.

In fact the relation with coefficients $(c_j)$ is the only
rational linear relation up to scalars among the $\alpha^{a_j}$.
For comparison, see \cite[Theorem~1.1]{ASZ} for the general
structure of multiple nontorsion roots of sparse polynomials.
Let $W$ be the $\overline{\Q}$-span of the rows
$\big((\alpha')^{a_j}\big)_{1\le j\le t}$ as $\alpha'$ ranges
over the conjugates of $\alpha$. This space is defined over
$\Q$ by Galois invariance. A basis chosen from the rows has
entries of height $|a_j|h(\alpha)\ll_F1$ by \eqref{mv:size}.
Its maximal minors therefore give a rational Pl\"ucker point of
bounded height, since their orders and number are bounded.
There are only finitely many such points. If $W$ had codimension
at least two we could choose an independent rational relation
from a fixed finite list. The corresponding Laurent polynomial
would again be coprime to $F$ by the Newton polytope argument,
contradicting the same intersection theorem. In particular
$R(\beta)\ne0$, since the vector $(a_jc_j)$ is not proportional
to $(c_j)$. This proves simplicity.

\subsection{The auxiliary curves}

The role of Theorem~\ref{jet:asym} is to bound the total
contribution of critical values close to $1$. Recall that for
$z\in L\setminus\{0,1\}$ the product formula gives
\[
 [L:\Q]\mathcal E_L(z)=
 \sum_{\mathfrak p}(\ord_{\mathfrak p}(z-1)-1)_+\log\mathrm N\mathfrak p
 +\sum_{\tau:L\hookrightarrow\C}\log^-|\tau(z)-1|,
\]
where $\log^- x=\max(0,-\log x)$. Thus a zero of order one at
a finite prime costs nothing in this estimate. Such zeros will
supply the ramification.

\paragraph{Omitting a relation.}
Choose a Lenstra--Lenstra--Lov\'asz (LLL) reduced basis $v_1,\ldots,v_{s-1}$ of
$u^\perp\cap\Z^s$. With $\ell_i=\|v_i\|$ we have
$\prod_i\ell_i\asymp N$.
Indeed the product of the lengths in a reduced basis is comparable
to the covolume in fixed dimension \cite[Proposition~1.6, (1.8)]{LLL}.
The covolumes of a primitive lattice and its integral orthogonal
complement agree, since their primitive exterior products are
Hodge dual up to sign. In particular the normalized $v_i$
have exterior product of norm bounded away from zero, so the
normalized basis of $u^\perp$ and its dual have bounded norms.

Complete the $v_i$ to a unimodular matrix of rows with last
row pairing to one with $u$. Its inverse has columns
$h_1,\ldots,h_{s-1},u$. We may add multiples of $u$ to
the $h_i$, changing only the last row of the original matrix.
Reducing the components parallel to $u$ in this way gives
\begin{equation}\label{mv:dual}
 h_i=c'_i u+k_i/\ell_i,\qquad |c'_i|\le1,\qquad k_i\perp u .
\end{equation}
The $k_i$ are dual to the normalized $v_i$ in $u^\perp$, so
$u/N,k_1,\ldots,k_{s-1}$ form a basis with both matrix and
inverse bounded in norm.

Take $C_*$ as in \eqref{jet:main}.
Set $B_0=10(C_*+10)$ and
$\mathcal I=\{i:\ell_i\ge(\log N)^{B_0}\}$.
The product bound ensures that
$\mathcal I\ne\varnothing$ eventually. The lattice orthogonal
to all $v_j$ with $j\notin\mathcal I$ has two useful bases.
One consists of $u$ and the $h_i$ for $i\in\mathcal I$.
Another, obtained by reduction, consists of vectors
$e_1,\ldots,e_b$ of lengths $(\log N)^{O_F(1)}$, since the
covolume is bounded by $\prod_{j\notin\mathcal I}\ell_j$.
At least one $D_{e_j}F(\beta)$ is nonzero because $R(\beta)\ne0$.

For $i\in\mathcal I$ omit just the relation $X^{v_i}=1$,
retaining $X^{v_j}=1$ for $j\ne i$. On this two-dimensional
torus the dual basis gives the coordinates
\[
             X=T^u S^{h_i},\qquad S=X^{v_i}.
\]
Put $A_i=D_{h_i}F$ and let
$\mathcal C_i$ be the set of points $r$ of this torus at which
\[
                 F(r)=R(r)=0,\qquad A_i(r)\ne0 .
\]
Each such point is isolated in the intersection. Indeed,
near $r=(T_r,S_r)$ in these coordinates the curve $F=0$ is a graph with derivative
$\mathrm dS/\mathrm dT=-SR/(TA_i)$. It cannot be constant,
since $F(T^u S_r^{h_i})$ has distinct powers of $T$. Thus the
derivative has an isolated zero on the graph. Write
\[
 j_r=\ord_{Z=0}F(r(1+Z)^u),\qquad
 L_r=[Z^{j_r}]F(r(1+Z)^u).
\]
Since the partial derivative in $S$ is nonzero, $j_r$ is the
order of $S-S_r$ on the graph. We have $2\le j_r<t$. Indeed
the first $t$ Taylor coefficients, of orders $0,\ldots,t-1$,
are obtained from the vector $(c_jr^{b_j})_j$ by the invertible
matrix $\big(\binom{a_j}{k}\big)_{0\le k<t,\,1\le j\le t}$,
whose determinant is a nonzero multiple of the Vandermonde
determinant on the $a_j$.

\subsection{Heights of the critical points}

We need a saving in both the number and the total height of
the points $r$. Put $M_i=N/\ell_i$, $K_r=\Q(r)$,
$D_r=[K_r:\Q]$ and $\delta_r=\delta_{K_r}$.
The sums below include all conjugates individually.
We claim that
\begin{align}
 \#\mathcal C_i &\ll M_i,\label{mv:card}\\
 \sum_{r\in\mathcal C_i}\Big(\sum_j h(r_j)+
                h(A_i(r))+h(L_r)+\delta_r\Big)
                        &\ll M_i\log N .\label{mv:heights}
\end{align}
Here $r_j$ are the coordinates of $r$. Choose an LLL-reduced basis
$b,c$ of the lattice orthogonal to the $v_j$ for $j\ne i$.
Its lengths $B,C$ satisfy $BC\asymp M_i$, by the covolume
identity and the uniform conditioning of the normalized rows.
The lattice is saturated, so $X=x^b y^c$ gives coordinates
on the torus, with inverse given by characters. In these
coordinates write $f,p$ for $F,R$ after
multiplication by monomials making them polynomials divisible
by neither variable. They have bidegrees $(O(B),O(C))$ and
sums of absolute coefficients $O(N)$.

\paragraph{Elimination.}
To retain control of the coefficients we work with the Sylvester
matrix of $f,p$ even when they have a common component. Let
$D$ be their gcd in $\Q[x,y]$, and put $m_1=\deg_y f$,
$m_2=\deg_y p$. Over $\Q(x)$ the Sylvester map
\[
 (A,B')\longmapsto Af+B'p,\qquad
 \deg_y A<m_2,\quad\deg_y B'<m_1
\]
has rank $h_0=m_1+m_2-\deg_y D$. Indeed its kernel consists of
the multiples of $(p/D,-f/D)$ by polynomials in $y$ of degree
less than $\deg_y D$. Here $m_1>0$ by full affine rank, since
distinct terms remain distinct on the line. Choose a nonzero
minor $U(x)$ of size $h_0$. It has integral coefficients, degree
$O(BC)$ and sum of absolute coefficients at most
$\exp(O(C\log N))$ by expansion of the determinant.

Suppose $k$ points of $\mathcal C_i$ have first coordinate $x_0$.
At each of them $D$ is nonzero by isolation. The image at $x_0$
is contained in $D(x_0,y)$ times the space of polynomials of
degree less than $h_0$ vanishing at the $k$ distinct second
coordinates. We have $k\le h_0$, since at least one of
$f/D,p/D$ remains nonzero at $x_0$ as a polynomial in $y$ and
has degree at most $h_0$. Thus the rank drops by at least $k$,
and $(x-x_0)^k$ divides $U$ by constant row operations.

This proves \eqref{mv:card}. For each Galois orbit $\Omega$
of first coordinates let $k_\Omega$ denote the number of points
above any one member and let $m_\Omega$ be its primitive integral
minimal polynomial. By Gauss's lemma
$\prod_\Omega m_\Omega^{k_\Omega}$ divides $U$ in $\Z[x]$.
The logarithmic Mahler measure of this product equals
$\sum_r h(x(r))$, while that of the complementary integral
factor is nonnegative. Jensen's formula, followed by the same
argument with the variables interchanged, gives
\[
 \sum_r h(x(r))\le \log\|U\|_1\ll C\log N,\qquad
 \sum_r h(y(r))\ll B\log N
\]
by symmetry, with $\|U\|_1$ the sum of absolute coefficients.
Since $r_j=x(r)^{b_j'}y(r)^{c_j'}$ for the entries $b_j',c_j'$
of $b,c$, this gives $\sum_{r,j}h(r_j)\ll BC\log N$.
The coefficients of $A_i$ and $[Z^{j_r}]F(X(1+Z)^u)$ are
$c_j(b_j\cdot h_i)$ and $c_j\binom{a_j}{j_r}$, respectively,
of size $N^{O_F(1)}$. Their supports lie in that of $F$.
This proves the asserted bounds for $A_i(r)$ and $L_r$.

\paragraph{The residue fields.}
There is a basis of $K_r$ over $\Q$ selected from
$x(r)^a y(r)^b$ with $0\le a\ll B$ and $0\le b\ll C$.
Indeed, bihomogenize $f/D,p/D$ with
their actual bidegrees $\mathbf d_1,\mathbf d_2$ on
$\PP^1\times\PP^1$. There is no common component, even at the boundary,
because the bidegrees are exact and both variables have been
removed as factors. If $Z$
is the resulting finite intersection scheme, the Koszul resolution
gives
\[
 0\longrightarrow\OO\longrightarrow
 \OO(\mathbf d_1)\oplus\OO(\mathbf d_2)\longrightarrow
 \mathcal I_Z(\mathbf d_1+\mathbf d_2)\longrightarrow0 .
\]
Vanishing of higher cohomology of the first two terms shows
that forms of bidegree $\mathbf d_1+\mathbf d_2$ restrict
surjectively to $Z$, hence to the closed point with residue
field $K_r=\Q(x(r),y(r))$. This proves the assertion.

Let $\lambda_1,\ldots,\lambda_{D_r}$ be such a basis and $\mathcal A$
the fractional ideal it generates. The discriminant of the
basis has absolute value at least
$(\mathrm N\mathcal A)^2|\operatorname{Disc}K_r|$ by the
index of its $\Z$-span in $\mathcal A$. Hadamard's
inequality at infinity and the identity
$\ord_{\mathcal P}\mathcal A=\min_j\ord_{\mathcal P}(\lambda_j)$
at finite places give
\[
 \delta_r\le\log D_r+2h([\lambda_1:\cdots:\lambda_{D_r}])
        \le\log D_r+O(Bh(x(r))+Ch(y(r))).
\]
Since $D_r\le\#\mathcal C_i$, this completes \eqref{mv:heights}.

\paragraph{The critical values.}
Passing to $S_r=r^{v_i}$ costs a factor of $\ell_i$ for the
height. The radical has no such loss, since a nonunit place
of this monomial is a nonunit place of at least one coordinate,
and $\rho_{K_r}(r_j)\le2h(r_j)$. Thus
\[
 \sum_{r\in\mathcal C_i} h(S_r)\ll N\log N,\qquad
 \sum_{r\in\mathcal C_i}\rho_{K_r}(S_r)\ll M_i\log N .
\]
Apply \eqref{jet:main} with parameter $\lceil(\log N)^6\rceil$.
The height term contributes $O_F(N/(\log N)^5)$ to the sum
over $i,r$. By \eqref{mv:card} and \eqref{mv:heights}, all
other terms contribute $O_F(\sum_{i\in\mathcal I}M_i
(\log N)^{7C_*+1})$. Since $M_i=N/\ell_i$ and
$\ell_i\ge(\log N)^{B_0}$, \eqref{mv:size} gives
\begin{equation}\label{mv:loss}
 \sum_{i\in\mathcal I}\left(M_i\log N+
  \sum_{\substack{r\in\mathcal C_i\\S_r\ne1}}
   \mathcal E_{K_r}(S_r)\right)=o(d).
\end{equation}

\subsection{Local estimates for a derivative of low order}

For each rational prime $\ell$ fix an embedding of $\overline{\Q}$
in $\C_\ell$, the completion of $\overline{\Q_\ell}$, and put
$v(z)=-\log|z|_\ell$, so $v(\ell)=\log\ell$. At infinity put
$v(z)=-\log|z|$. We put $v(0)=+\infty$ and $v^+(z)=\max(0,v(z))$.
When summing over roots or critical points we count all
conjugates separately, and each rational place once. For
example, for $z\in L^\times$ in a number field $L$,
\[
 \sum_{\tau:L\hookrightarrow\C_\ell}v^+(\tau z)
   =\sum_{\mathfrak p\mid\ell}
       (\ord_{\mathfrak p}z)_+\log\N\mathfrak p .
\]
Indeed $e_{\mathfrak p}f_{\mathfrak p}$ embeddings induce
$\mathfrak p$, and $v(\tau z)=(\ord_{\mathfrak p}z)
(\log\ell)/e_{\mathfrak p}$ for each.

Let $q$ be the gcd of the $a_j-a_1$. It divides every maximal
minor of the matrix of exponent differences, by applying the
adjugate and using primitivity of $u$. Hence $q\ll_F1$.
For each root $\alpha$ of $H$, put $\beta=\alpha^u$ and use
the local quantity
\begin{equation}\label{mv:budget}
 E_v(\alpha)=\sum_j|v(\beta_j)|
       +\sum_{\varnothing\ne I\subsetneq\{1,\ldots,t\}}v^+(F_I(\beta))
       +\sum_{j:\,D_{e_j}F(\beta)\ne0}v^+(D_{e_j}F(\beta))
       +E_v^* ,
\end{equation}
where $E_v^*=v(t!\,q)$ at finite places and
$E_\infty^*=1+\log(1+\max_j\|e_j\|)$ otherwise. Then
\begin{equation}\label{mv:budgetsum}
                   \sum_{\alpha,v} E_v(\alpha)\ll_F d\log\log N.
\end{equation}
Indeed $h(\beta_j)\ll_F1$ by \eqref{mv:size}. Each nonzero
evaluation in \eqref{mv:budget} has height $O_F(\log\log N)$,
using the size of the $e_j$. The sum of $v^+$ over all places
and all conjugates is $d$ times the height, and for $|v|$ it is
twice this quantity. Finally $\log(t!\,q)\ll_F1$.

Write $E=E_v(\alpha)$. At a finite place there exists
$1\le k<t$ with
\begin{equation}\label{mv:jet}
              v\big([Z^k]F(\beta(1+Z)^u)\big)\ll E .
\end{equation}
Indeed the integers $n_j=(a_j-a_1)/q$ belong to at least
two residue classes modulo $\ell$. There is a polynomial over
$\mathbb Z_\ell$ of degree below $t$ taking value one at all
$n_j$ in a chosen class and zero at the rest. This follows by
the Chinese remainder theorem on the products of $(X-n_j)$
from the different classes, since their mutual resultants
are units. Substituting $(D_u-a_1)/q$ for $X$ and evaluating
at $\beta$ gives a nonzero proper subsum, with valuation at
most $E$. Thus some $D_u^k F(\beta)$ with $1\le k<t$ has
valuation $\le E+(t-1)v(q)$. This implies \eqref{mv:jet},
since $D_u$ corresponds to $(1+Z)\partial_Z$ on this curve,
and iterating the latter operator at zero gives an integral
linear combination of the Taylor coefficients up to order $k$.

At infinity we have
\begin{equation}\label{mv:archjet}
             \max_{1\le k<t}|[z^k]F(\beta\exp(z u/N))|
                                  \ge e^{-O(E)} .
\end{equation}
To see this, split the bounded frequencies $a_j/N$ at the gap
$\Delta/N\gg1$ used above. The polynomial of degree below $t$
interpolating zero and one on the two groups has bounded
coefficients. In Newton's divided differences with the nodes
sorted, every positive order difference within one group
vanishes and all mixed differences have outer nodes separated
by at least the gap. Applying the polynomial to $D_{u/N}$
gives a nonzero proper subsum, proving \eqref{mv:archjet}.

\subsection{The finite places}

We prove the inequality
\begin{equation}\label{mv:finite}
       \sum_{\alpha,\,v\ \mathrm{finite}} v^+(R(\beta))
       \le \log|\operatorname{Disc}K|+O_F(d\log\log N).
\end{equation}
We first associate a small derivative at $\alpha$ to nearby
critical points. When a critical value meets $1$ to first
order at a good prime, the local derivative measures exactly
the tame ramification there. All other contributions will be
bounded by the height estimates.

\paragraph{Locating critical points.}
By \eqref{mv:budgetsum} it suffices to consider $v(R(\beta))>E$.
Some $i\in\mathcal I$ then satisfies $v(A_i(\beta))\le E$.
Otherwise $v(D_{e_j}F(\beta))>E$ for every $j$, since the $e_j$
are integral combinations of $u$ and the $h_i$, $i\in\mathcal I$.
This contradicts \eqref{mv:budget} for a nonzero derivative.
Fix one such $i$.

Consider
\[
                  f(Z,Y)=\lambda F(\beta(1+Z)^u(1+Y)^{h_i})
\]
where $\lambda$ is the reciprocal of a monomial $\beta^{b_j}$
of largest absolute value. All coefficients are integral,
including for negative exponents, and $|v(\lambda)|\ll E$.
Set $a=f_Y(0,0)=\lambda A_i(\beta)$, so $0\le v(a)\ll E$.
After putting $Z=a^2 w$, $Y=a y$ and dividing by $a^2$ we
have an integral formal equation with linear coefficient one
in $y$ at the origin. Indeed a term $Z^jY^k$ acquires
the factor $a^{2j+k-2}$ and the linear term $aY$ becomes $y$.
Recursion gives a unique solution $y(w)$ with constant term
zero and integral coefficients. Thus
$\phi(w)=a y(w)$ converges for $|w|_\ell<1$ and
\[
 f(a^2 w,\phi(w))=0,\qquad
 \phi'(0)=-a\lambda R(\beta).
\]
The derivative $f_Y(a^2 w,\phi(w))/a$ of the transformed
equation is an integral power series with constant term one,
hence a unit throughout this disc. By \eqref{mv:jet} some
coefficient of degree $k<t$ of $f(a^2w,0)$ has valuation
at most $O(E)+v(\lambda)+2k\,v(a)=O_F(E)$. Subtracting
$f(a^2w,\phi(w))$ shows that $f(a^2w,0)$ is a multiple of
$\phi(w)$ in the ring of integral power series. Some coefficient
of $\phi$ of degree between one and $k$ must therefore have
valuation $O_F(E)$. Since $v(t!)\le E$, it follows that
\[
               v([w^j]\phi')\le C E\qquad
                     \text{for some }0\le j\le t-2
\]
with $C$ depending only on $F$.

For a sufficiently large constant $\Lambda$ depending only on $F$,
\begin{equation}\label{mv:local}
 v(R(\beta))\le O_F(E)+
      \sum_{\substack{\phi'(w)=0\\v(w)>\Lambda E}} v(w)
\end{equation}
with zeros counted with multiplicity. To see this, put
$b=\Lambda E+\eta$ for $\eta>0$. The negative logarithm
$\mu_b$ of the Gauss norm of $\phi'$ at radius $e^{-b}$ is
at most $CE+(t-2)b$. If $\Lambda>C$, integrality shows that
no term of degree above $t-2$ attains this norm. There are
therefore at most $t-2$ zeros in the closed disc and
\[
  v(\phi'(0))-\mu_b
     =\sum_{\substack{\phi'(w)=0\\v(w)\ge b}} (v(w)-b)
\]
by the zero count and the nonarchimedean Poisson--Jensen
formula \cite[Theorems~2.4.4 and~2.5.1]{PAdic}.
For constant $\phi'$ the identity is immediate.
Let $\eta$ decrease to zero through values giving radii in
the value group. The union of the discs still contains at most
$t-2$ zeros. As $v(\phi'(0))=v(R(\beta))+O_F(E)$, this gives
\eqref{mv:local}, including when $E=0$.

Every such zero gives a point $r\in\mathcal C_i$ with
\begin{align*}
 T_r&=\alpha(1+a^2w),& S_r&=1+\phi(w),\\
 v(T_r/\alpha-1)&\ge v(w),& v(S_r-1)&\ge v(w),
\end{align*}
as follows by differentiating the implicit equation and using the nonvanishing of $f_Y$. The
points are algebraic by isolation, even though the analytic
argument took place over $\C_\ell$. We say that $\alpha$ is
assigned to $r$ at $v$. For given $i,r,\alpha$
the zero $w$ is unique. Since $T=\alpha(1+a^2w)$ is a
local parameter up to translation and scaling, the order of
$1+\phi(w)-S_r$ at this zero is $j_r$. Thus its multiplicity
as a zero of $\phi'$ is $j_r-1$.

Set $m_r'=0$ if $S_r\ne1$ and $m_r'=j_r$ otherwise. For
an assigned pair and $S_r\ne1$ we have
\begin{equation}\label{mv:eval}
               v(F(T_r^u))=v(A_i(r))+v(S_r-1).
\end{equation}
Indeed $\lambda A_i(r)$ has valuation $v(a)$ from the unit
condition on $f_Y/a$. In the expansion from $r$ in the
$S$-direction, all coefficients after multiplication by
$\lambda$ are integral since $1+a^2w,1+\phi(w)$ are units.
Choosing $\Lambda$ also larger than the implied constant
in $v(a)\ll E$, the increment $1/S_r-1$ has valuation strictly
greater than $v(a)$. Hence the linear term dominates. This proves \eqref{mv:eval} and shows $T_r$ is not a root
of $P$ in this case. For $S_r=1$, the root $T_r$ has
multiplicity $j_r$ in $P$ and does not occur in $H$ by
simplicity of its roots in $P$.

\paragraph{Simple contact.}
Call a prime $\mathfrak p$ of $K_r$ over $\ell$ good if
$\ell>t$, it is unramified over $\Q$, and all $c_j$,
the coordinates of $r$, $A_i(r)$ and $L_r$ are units there.
For fixed $i$ we have
\[
 \sum_{r\in\mathcal C_i}\frac{1}{D_r}
          \sum_{\mathfrak p\ \mathrm{bad}}\log\mathrm N\mathfrak p
                 \ll M_i\log N .
\]
Indeed, for a fixed $r$, the ramified primes have normalized weight
at most
$\delta_r$ by the different formula
\cite[Ch.~III, Proposition~13]{SerreLF}. The rational primes dividing $t!\prod_j c_j$ have
normalized weight at most $\log|t!\prod_j c_j|$. For the
other exclusions sum $\rho_{K_r}$ over the indicated nonzero
values and use \eqref{mv:card} and \eqref{mv:heights}.

Suppose an assignment induces a good prime of $K_r$ with
$\ord_{\mathfrak p}(S_r-1)=1$. The field
$L=(K_r)_{\mathfrak p}$ is unramified over $\Q_\ell$ and
$T_r$ is a unit in $L$, since it is a character of $r$.
By \eqref{mv:eval}, $P(T_r(1+Z))$ has constant term of order
one in $L$. Its reduction has order $j_r$ at zero. Indeed as
formal series modulo the maximal ideal it agrees with
$T_r^{-m}(1+Z)^{-m}F(r(1+Z)^u)$, and $L_r$ is a unit.
The leading coefficient is a unit as well. After dividing by
it, lift the coprime factors $Z^{j_r}$ and the residual factor
by Hensel's lemma. The lift of the latter has unit constant term.
The monic lift of the former is thus Eisenstein of degree $j_r$
and contains all roots reducing to zero, including
$\alpha/T_r-1$.

It follows that $L(\alpha)/L$ is totally ramified of degree
$j_r$. Since unramified extensions remain unramified after base
change, $\Q_\ell(\alpha)/\Q_\ell$ has ramification index $j_r$
as well. Furthermore
\[
        v(R(\beta))=v(P'(\alpha))=\frac{j_r-1}{j_r}\log\ell .
\]
Indeed $\alpha$ and $T_r$ are units, the complementary factor
is a unit at $\alpha/T_r-1$, and the leading term of the
Eisenstein factor's derivative dominates there since $\ell>j_r$.
A prime $\mathcal P$ of $K$ with ramification index $e=j_r$
and residue degree $f$ accounts for $ef$ embeddings. Counting
a pair $(\alpha,v)$ only once even if several assignments give
simple contact, we bound the contribution over $\mathcal P$ by
\[
 ef\,\frac{e-1}{e}\log\ell=(e-1)\log\mathrm N\mathcal P.
\]
Since $e=j_r<t<\ell$, this is the tame contribution to
$\log|\operatorname{Disc}K|$ by the different formula
\cite[Ch.~III, Proposition~13]{SerreLF}.

\paragraph{All other contacts.}
Remove all the pairs just counted. For the remaining pairs,
group the zeros in \eqref{mv:local} by $i,r$ and the rational
place $v$. Since $v(w)\le v(T_r/\alpha-1)$ and the multiplicity
is less than $t$, it suffices to estimate the sum of
$v(T_r/\alpha-1)$ over the distinct assigned roots for each
group. A bound that charges the critical value separately for
every assigned root would lose control of the multiplicity.
The Gauss norm of $P(T_r(1+Z))$ on the unit disc equals
that of $P(T_rZ)$ by integral translation. Applying the
Gauss norm formula after removing the zero of order $m'_r$
at the centre gives
\begin{align*}
 \sum_{\alpha\ \mathrm{assigned}}v(T_r/\alpha-1)
 &\le v\big([Z^{m'_r}]P(T_r(1+Z))\big)
               -\min_j\{v(c_j)+(a_j-m)v(T_r)\}\\
 &\le O_F\Big(\sum_j|v(r_j)|\Big)
    +\begin{cases}
        v^+(A_i(r))+v(S_r-1),&S_r\ne1,\\
        v^+(L_r),&S_r=1 .
      \end{cases}
\end{align*}
Indeed $v(T_r/\alpha-1)=v(\alpha/T_r-1)$ for assigned roots.
Also $v(S_r)=0$, so $v(r_j)=u_jv(T_r)$ and
$N|v(T_r)|\le\sum_j|v(r_j)|$. All $c_j$ are integral. The estimate for the first coefficient uses
\eqref{mv:eval} when $S_r\ne1$ and the definition of $L_r$
otherwise.

All terms other than $v(S_r-1)$ contribute $o(d)$ in total by
\eqref{mv:heights} and \eqref{mv:loss}. For $S_r\ne1$ and
$k=\ord_{\mathfrak p}(S_r-1)>0$, either $k\ge2$ or $\mathfrak p$
is bad, since all good simple contacts have been removed. Hence
\[
       k\le 2(k-1)_++\mathbf 1_{\mathfrak p\ \mathrm{bad}}.
\]
On each conjugacy orbit of $r$, summing over the embeddings
with a fixed $\mathfrak p$ changes $v(S_r-1)$ to
$k\log\N\mathfrak p$. If only some embeddings occur, this remains an upper
bound. The sum over $\mathfrak p$ is unnormalized here. There
are exactly $D_r$ conjugates in the orbit, each contributing
the same normalized quantity $\mathcal E_{K_r}(S_r)$ to
\eqref{mv:loss}. This accounts for the factor $D_r$ when we
pass back to that estimate.
Consequently the remaining contribution is bounded, up to a
constant depending on $F$, by
\[
 \sum_{i\in\mathcal I}\left(M_i\log N+
       \sum_{\substack{r\in\mathcal C_i\\ S_r\ne1}}
             \mathcal E_{K_r}(S_r)\right)=o(d).
\]
Together with \eqref{mv:local} and \eqref{mv:budgetsum} this
proves \eqref{mv:finite}.

\subsection{The archimedean estimate}

We need
\begin{equation}\label{mv:arch}
       \sum_\alpha \log^-|R(\beta)/N|\ll_F d\log\log N .
\end{equation}
There are two scales in the proof. A disc of radius comparable
to a negative power of $N$ would cost $O(\log N)$ per root in
Jensen's formula. We first use a larger disc to count the roots
that actually require the smaller one.

\paragraph{A local inequality.}
Fix $\alpha$ and take $E=E_\infty(\alpha)\ge1$.
If $|R(\beta)/N|<\exp(-C_0 E)$ for a sufficiently large fixed
$C_0$, then
\[
      |D_{k_i}F(\beta)|\ge e^{-C_0 E}
                 \qquad\text{for some }i\in\mathcal I.
\]
In fact some $|D_{e_j}F(\beta)|\ge e^{-E}$, and the $e_j$
have expansions in $u/N,k_i$ for $i\in\mathcal I$ with
coefficients $O(\|e_j\|)$ by \eqref{mv:dual} and uniform conditioning.
Use this $i$ and put
\[
             f(z,w)=F(\beta\exp(z u/N+w k_i)).
\]
Let $M\ge1$ bound the function and its first two derivatives
on the unit bidisc, and put $m_0=|f_w(0,0)|$. We may take
$M=e^{O(E)}$ and have $m_0\ge e^{-C_0E}$. With
$r_0=m_0/(8M)$ the map
\[
                w\longmapsto w-f(z,w)/f_w(0,0)
\]
contracts the closed disc $|w|\le r_0$ into itself whenever
$|z|\le r_0^2$. Indeed the derivative of the map has modulus
at most $2Mr_0/m_0=1/4$, and the image of zero has modulus
at most $M|z|/m_0\le r_0/8$. The fixed point $w=\phi(z)$ is
holomorphic in the open disc. On $|z|<e^{-C_1 E}$ for a suitable
$C_1$ we obtain
\[
 |\phi(z)|\le e^{C_1 E}|z|,\qquad
 |f_w(z,\phi(z))|\ge m_0/2,\qquad |\phi'(z)|\le 2M/m_0 .
\]
Indeed implicit differentiation gives the bound on $\phi'$,
and integration from zero gives the bound on $\phi$.

The function $\phi'$ has a Taylor coefficient of order at
most $t-2$ of absolute value $\ge e^{-C_2 E}$. This follows
from \eqref{mv:archjet} since
$f(z,0)=-\phi(z)\int_0^1 f_w(z,s\phi(z))\,ds$ and the first
$t$ coefficients of the integral are bounded by $e^{O(E)}$
by Cauchy's estimates. Thus for all $L\ge C_3 E$, with
$C_3$ sufficiently large,
\begin{equation}\label{mv:jensen}
   \log^-|R(\beta)/N|\le C_4(E+L)
              +\sum_{\substack{\phi'(z)=0\\ |z|<e^{-L}}}
                         \log(e^{-L}/|z|),
\end{equation}
and the sum has fewer than $t$ terms, counted with multiplicity.
To prove both assertions put $\varrho=e^{-L}$,
$\gamma_j=[z^j]\phi'(z)$ and $D=\max_{0\le j\le t-2}|\gamma_j|\varrho^j$.
Thus $D\ge e^{-C_2 E}\varrho^{t-2}$. On $|Z|\le2$, Cauchy's
estimates give
\[
 \frac{\phi'(\varrho Z)}{D}=
    \sum_{j=0}^{t-2}\frac{\gamma_j\varrho^j}{D}Z^j
                +O\big(e^{O(E)}\varrho\big).
\]
For every polynomial of degree at most $t-2$ with maximum
coefficient modulus one there is a circle $|Z|=a$,
$1\le a\le2$, on which its modulus is bounded below by
$\eta_t>0$. Indeed the maximum over $a$ of the minimum on this
circle is continuous and positive on a compact family.
For $C_3$ sufficiently large the error above is smaller than
$\eta_t/2$. Rouch\'e's theorem then bounds the number of zeros
by $t-2$, and $|\phi'|\ge\eta_tD/2$ on $|z|=a\varrho$.
Apply Jensen's formula on that disc and use
$\phi'(0)=-R(\beta)/(N f_w(0,0))$. Replacing the Jensen radius
$a\varrho$ by $\varrho$ in the sum costs at most $(t-2)\log2$.
This proves \eqref{mv:jensen}.

At a zero in \eqref{mv:jensen} we have $f_z=0$ and $f_w\ne0$.
By \eqref{mv:dual} this gives $R(r)=0$ and
$A_i(r)=f_w(z,w)/\ell_i\ne0$ at the corresponding point.
Explicitly the coordinates of $r\in\mathcal C_i$ are given by
\begin{equation}\label{mv:lift}
 \begin{aligned}
 r&=\beta\exp(z u/N+w k_i), &w&=\phi(z),\\
 T_r&=\alpha\exp(z/N-c'_i\ell_i w),&
 S_r&=\exp(\ell_i w).
 \end{aligned}
\end{equation}

\paragraph{Counting nearby roots.}
Roots with $|R(\beta)/N|\ge e^{-C_0E}$ contribute
$O_F(d\log\log N)$ in \eqref{mv:arch} by \eqref{mv:budgetsum}.
For each other root apply \eqref{mv:jensen} first at
\[
        L_0=(C_3+C_1+1)E+10\log\log N .
\]
When the sum over zeros is empty this gives
$O_F(E+\log\log N)$, again acceptable after summation.
Let $\mathcal B$ be the set of remaining roots. Each gives a
critical point as in \eqref{mv:lift} with
$|z|,|w|\le(\log N)^{-10}$, by the bound for $\phi$.
For each $r$ there are $O(1+\ell_i(\log N)^{-10})$
possible $w$, by the formula for $S_r$. For fixed $r,w$ the
possible $z$ satisfy
\[
                q_0(z):=F(r\exp(-z u/N-w k_i))=0.
\]
This nonzero exponential sum has $O_F(1)$ zeros in $|z|\le1$.
Indeed it satisfies the differential equation
$\prod_j(\partial_z+a_j/N)q_0=0$ with bounded coefficients.
Normalize the largest of $|q_0^{(j)}(0)|$, $0\le j<t$, to one.
The associated first-order system for these derivatives has
bounded matrix norm, so its matrix exponential is bounded on
$|z|\le4$. Some point of $|z|\le1$ satisfies $|q_0|\ge1/(t-1)!$
by Cauchy's inequality. Jensen's formula with radius three about
that point gives the count, since each zero in the unit disc
contributes at least $\log(3/2)$.

Each $z,w,r$ determines $\alpha^u$, hence $\alpha$ by primitivity. Thus
\[
  |\mathcal B|\ll_F\sum_{i\in\mathcal I}M_i
       \big(1+\ell_i(\log N)^{-10}\big)
                      \ll_F N(\log N)^{-10}.
\]
In particular $|\mathcal B|\log N=o(d)$ by \eqref{mv:size}.

\paragraph{The smaller disc.}
For $\alpha\in\mathcal B$, apply \eqref{mv:jensen}
anew with $L=C_5(E+\log N)$ for sufficiently large $C_5$.
The terms $O(E+\log N)$ have sum $O_F(d\log\log N)$
by the count just proved and \eqref{mv:budgetsum}.
By \eqref{mv:lift}, all zeros in this
application give
\[
   |S_r-1|+|T_r/\alpha-1|
           \le N e^{O(E)}|z|\le e^{-L/2}.
\]
In particular $|\alpha/T_r-1|<N^{-3}$. Also, if $S_r\ne1$,
\begin{equation}\label{mv:archvalue}
                    |F(T_r^u)|\ge
                        \tfrac12|A_i(r)|\,|S_r-1|.
\end{equation}
Indeed $|A_i(r)|=|f_w(z,w)|/\ell_i\gg e^{-C_0 E}/N$
by \eqref{mv:dual}. The coordinates of $r$ and their inverses
are bounded by $e^{O(E)}$. Put $\xi=\ell_i w$, so
$|\xi|\le e^{-L/2}$ on increasing $C_5$ if necessary. Since
$\|h_i\|\ll N$, expansion in $\xi$ gives
\[
 F(T_r^u)=F(r\exp(-\xi h_i))
         =-\xi A_i(r)+O(N^2 e^{O(E)}|\xi|^2).
\]
The error is at most one quarter of the linear term for
large $C_5$, and $|S_r-1|\le(1+o(1))|\xi|$. This proves
\eqref{mv:archvalue}. If $S_r=1$ then $T_r$
is a multiple root of $P$, hence is different from $\alpha$.
Thus $T_r\ne\alpha$ in either case and
\[
          \log(e^{-L}/|z|)
                   \le\log(N^{-2}/|\alpha/T_r-1|)
\]
since $|\alpha/T_r-1|\ll N e^{O(E)}|z|$ and
$N^3e^{O(E)}\le e^L$ for $C_5$ sufficiently large.

Group these last terms by $i,r$. For each fixed group
each $\alpha$ occurs at most $t$ times by the local count.
The numbers $\alpha/T_r-1$ in the group are zeros of
$F(T_r^u(1+Z)^u)$ with $0<|Z|<N^{-2}$. Apply Jensen's formula on
this disc, dividing by $Z^{j_r}$ when $S_r=1$ to remove the
zero at the centre. On the boundary we have $N|Z|=N^{-1}$ and, for every
group under consideration, $N|S_r-1|=o(1)$. Since
$T_r^u=r S_r^{-h_i}$ and $\|h_i\|\ll N$, the two perturbations
$(1+Z)^u$ and $S_r^{-h_i}$ change the moduli of the monomials
by bounded factors. Division by $Z^{j_r}$ costs at most
$2t\log N$ in the logarithm. Thus the logarithm of the
boundary supremum is at most $O_F(\log N+\sum_j|\log|r_j||)$.
The negative logarithm of the absolute value at zero is at most
\[
     \begin{cases}
       \log 2+\log^-|A_i(r)|+\log^-|S_r-1|,& S_r\ne1,\\
       \log^-|L_r|,& S_r=1 .
     \end{cases}
\]
By \eqref{mv:heights} and \eqref{mv:loss} the sum of these
bounds over all groups is $o(d)$, since the archimedean
proximity to $1$ is included in $\mathcal E_{K_r}(S_r)$ for
$S_r\ne1$. This proves \eqref{mv:arch}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{mv:main}]
Combining \eqref{mv:arch} and \eqref{mv:finite} by the product
formula in $K$ gives
\begin{align*}
 d\log N-O_F(d\log\log N)
 &\le \sum_\alpha\log|R(\alpha^u)|
   =\sum_{\alpha,\,v\ \mathrm{finite}} v(R(\alpha^u))\\
 &\le \log|\operatorname{Disc}K|+O_F(d\log\log N).
\end{align*}
This proves the required lower bound.
\end{proof}

\section{Discriminants and cyclic covers of plane curves}\label{mx:sec}

For a primitive integral factor $H$ of degree $d$ and bounded
Mahler measure, Mahler's inequality \cite[Theorem~1]{Mahler64}
gives $\log|\disc H|\le d\log d+O(d)$. If $d$ is half the
degree of the specialization,
the leading term still agrees with the lower bound of
Section~\ref{mv:section}. We shall show that under a suitable
irreducibility hypothesis on cyclic covers, a factor attaining
this lower bound must account for almost the entire degree.

We work over a number field $K$ and put
$n_v=[K_v:\mathbb Q_v]/[K:\mathbb Q]$. For a nonzero polynomial $G$
let $A_v(G)$ be the sum of the absolute values of its coefficients
at an infinite place and their maximum at a finite place. Write
\[
 h_1(G)=\sum_v n_v\log A_v(G),\qquad
 D_K(H)=\sum_{v\nmid\infty}n_v\log
       \frac{\|H\|_v^{2d-2}}{|\operatorname{disc}H|_v},
\]
where $H\in K[T]$ is squarefree of degree $d\ge1$ and
$\|H\|_v$ is the Gauss norm. Both quantities are invariant
under scalar multiplication. Each summand in $D_K(H)$ is
nonnegative, as one sees by scaling $H$ to be primitive locally.
For a primitive integral $H$ over $\mathbb Q$ this gives
$\log|\operatorname{disc}H|$. Enlarging $K$ does not change
the sum.

Fix $K$ and $0<\sigma<1$. Consider varying polynomials
\[
 G(x,y)=\sum_j c_j x^{r_j}y^{s_j}\in K[x,y],\qquad
 \deg_x G\le L,\quad \deg_y G=m,
\]
with distinct exponent pairs and $L$ a positive integer.
Let $G_0\in K[x,y]$ be a divisor of $G$ of $y$-degree $n$,
divisible by neither $x$ nor $y$.
For a positive integer $B$ put
\[
 N=nB,\qquad \delta=\sigma/1000,\qquad Q=\lfloor N^\delta\rfloor .
\]
As $N\to\infty$ assume
\begin{equation}\label{mx:sizes}
 h_1(G)=O(1),\qquad 1\le n\le m,\qquad 1\le L\le B N^{-\sigma}.
\end{equation}
For $1\le q\le Q$ write $B=qB_q+a_q$, with $0\le a_q<q$.

\begin{theorem}\label{mx:th}
Suppose that for every $1\le q\le Q$ the polynomial
\begin{equation}\label{mx:covers}
              G_0(x,x^{a_q}z^q)
\end{equation}
is irreducible in $K[x^{\pm1},z^{\pm1}]$. Let $H\in K[T]$
be a squarefree divisor of $G_0(T,T^B)$ of degree $d\ge1$,
with $H(0)\ne0$. Then
\begin{equation}\label{mx:disc}
  D_K(H)\ge (1-o(1))\,d\log N \qquad\Longrightarrow\qquad
                             d\sim N .
\end{equation}
\end{theorem}

Why is ordinary equidistribution insufficient here? For the
nontorsion irreducible factors in Section~\ref{mv:section}, \eqref{mv:size}
and Bilu's theorem \cite[Theorem~1.1]{Bilu} give weak convergence
of the orbit measures to Haar measure on the unit circle.
For a quantitative version see \cite[Theorem~1.2]{DNS}.
Yet taking alternate vertices of a regular $2b$-gon gives
the same limiting distribution as taking all the vertices.
To detect the missing half, one needs information at the
spacing of the grid.

We shall index almost all the roots of $H$ by pairs $(i,k)$
with $1\le i\le n$ and $k\in\mathcal I_i\subseteq\Z/B\Z$. Write
$d_i=|\mathcal I_i|$. The key estimate is
\[
 \sum_{i=1}^n\sum_{l=1}^{B-1}
  \left|\sum_{k\in\mathcal I_i} \exp(2\pi\mathrm i lk/B)\right|^2
       =\sum_{i=1}^n d_i(B-d_i)=o(dB).
\]
The first equality is Parseval's identity. To prove the estimate
we form an evaluation determinant on each cover. We use
truncations of $G$ because $G_0$ itself need not have small
height. A large discriminant forces all these determinants
to be large. The cover of order $q$ separates the indices $k$
according to their residues modulo $q$, giving control of
frequencies near the multiples of $B/q$. Summing over $q$
will supply the necessary logarithmic gain. The same determinants
also force $\sum_i|d_i-d/n|=o(d)$, so the estimate implies
$d\sim nB$.

\subsection{Truncations and the discriminant}

For a polynomial $P$ of degree $D$ write
\[
 R_l(P;T)=\sum_{j\ge D-l}([T^j]P)\,T^{j-D+l}
      \qquad(0\le l<D).
\]
At a nonzero root of $P$ the same value is given by the negative
of the complementary sum, a polynomial in $T^{-1}$. This observation
also gives the comparison with the relative discriminant.
If $H$ is irreducible, $H(0)\ne0$ and $E=K(\alpha)$ for a root
$\alpha$, the relative discriminant ideal satisfies
\begin{equation}\label{mx:relative}
 \frac{\log\mathrm N_{K/\mathbb Q}\mathfrak d_{E/K}}{[K:\mathbb Q]}
         \le D_K(H).
\end{equation}
Indeed, at each finite $v$, let $H_v$ be a primitive integral
multiple of $H$ over $K_v$. The elements
$1,R_1(H_v;\alpha),\ldots,R_{d-1}(H_v;\alpha)$ are integral in
$E\otimes_K K_v$, by using the two expressions in every component.
Their determinant in the power basis is the $(d-1)$st power
of the leading coefficient of $H_v$. Thus their trace discriminant
is $\operatorname{disc}H_v$, which is divisible by the local
discriminant of the maximal order. Here
$|\disc H_v|_v=|\disc H|_v/\|H\|_v^{2d-2}$, giving
\eqref{mx:relative} on taking norms.

For $K=\Q$ and $H$ primitive integral we may take $H_v=H$
at every finite place. Up to adding integral multiples of $1$,
the resulting elements give the basis of Birch and Merriman
\cite{Birch}. See
Nakagawa \cite[Proposition~1.1]{Nakagawa} for the discriminant
identity and Wood \cite[\S2.1]{Wood} for the construction for
binary forms. We shall use both expressions for a truncation
again, this time for the ambient polynomial $G(T,T^B)$.

\paragraph{A determinant inequality.}
We now prove Theorem~\ref{mx:th}. Put $P(T)=G(T,T^B)$.
Since $L<B$, both specializations are nonzero and $d\le N+L$.
Write $\alpha_1,\ldots,\alpha_d$ for the roots of $H$.
Consider a nonsingular $d$ by $d$ evaluation matrix $V$ each
of whose rows has two expressions on these roots, one polynomial
in $T$ and one polynomial in $T^{-1}$, both over $K$.
Suppose each expression has Gauss norm at most $A_v=A_v(G)$
for every finite $v$. We claim
\begin{equation}\label{mx:chord}
 2\sum_{v\mid\infty}n_v\log\frac{|\det V|_v}{A_v^d}
                \ge D_K(H)-2d h_1(G).
\end{equation}
Here the entries are evaluated in a splitting field, with the
absolute values extended arbitrarily. The square $(\det V)^2$
belongs to $K$ by symmetry. At a finite place
split the columns into the groups $|\alpha_i|_v\le1$ and
$|\alpha_i|_v>1$ and expand along the two groups. After dividing
each row by a coefficient of $G$ of maximal absolute value,
the minors are integral polynomial multiples of the Vandermonde
in the roots of the first group or in the inverses of the second.
The factors for cross pairs in the following product equal one.
We obtain
\[
 \frac{|\det V|_v}{A_v^d}\le
  \prod_{i<j}\frac{|\alpha_i-\alpha_j|_v}
    {\max(1,|\alpha_i|_v)\max(1,|\alpha_j|_v)}
 =\frac{|\operatorname{disc}H|_v^{1/2}}{\|H\|_v^{d-1}},
\]
where the equality uses multiplicativity of the Gauss norm.
The product formula proves \eqref{mx:chord}.

The rows $R_l(P;T)$, $0\le l<d$, are independent by their
degrees. At each infinite place all entries have absolute
value at most $A_v$, by choosing the appropriate expression
on either side of the unit circle. Hadamard's inequality gives
\begin{equation}\label{mx:trivial}
             D_K(H)\le d\log d+2d h_1(G).
\end{equation}
The hypothesis in \eqref{mx:disc} now gives $d\ge N^{1-o(1)}$.
Since $d\le N+L$, the conclusion already holds along any
subsequence with $d>N$. We may thus suppose
\[
          N^{1-\delta}\le d\le N.
\]
Put
\[
 E=N^{1-30\delta},\qquad
 \Delta=d+\big(d\log N-D_K(H)\big)_+ .
\]
Thus $E\log N=o(d)$ and $d\le\Delta=o(d\log N)$. In what follows we may discard $O(E)$ roots
at a cost of $O(\Delta)$ in the logarithm of a determinant. All estimates below are uniform in $q\le Q$.

\subsection{Independent rows on each cover}

Fix $1\le q\le Q$ and put $a=a_q$. The purpose of the cover
is to make the powers $1,z,\ldots,z^{q-1}$ available in the
determinant. On $y=x^a z^q$ take the functions
\begin{align}
 F_\lambda(x,y)&=\sum_{s_j\ge m-\lambda}c_j x^{r_j}y^{s_j-m+\lambda},
                  &&0\le \lambda<n,\label{mx:trunc}\\
 x^l z^b F_\lambda(x,y),&\qquad 0\le b<q,\quad 0\le l<h_q,
     &&h_q=\left\lfloor\frac{d}{nq}\right\rfloor-4(L+q+1).
 \label{mx:basis}
\end{align}
Since $d/(nq)\ge BN^{-2\delta}$
and $B\ge N^\sigma$, we have $h_q\asymp d/(nq)>0$.
At $x=\alpha_i$, $z=\alpha_i^{B_q}$, $y=\alpha_i^B$
an alternative expression is obtained by writing
\[
 F_\lambda=-\sum_{s_j<m-\lambda}c_j x^{r_j}y^{s_j-m+\lambda}.
\]
All powers in the first expression for \eqref{mx:basis} are
nonnegative and those in the second are negative, since
\[
 l+bB_q+L-B\le h_q-1+L-B_q-a<0
\]
by $d\le nB+L$. Thus the same local bounds apply to these rows.

Suppose the evaluations were dependent. Taking remainders
modulo $H$ shows that dependence can be tested over $K$,
since $H$ is squarefree. A nontrivial $K$-linear combination
$J(x,y,z)$ of the functions in \eqref{mx:basis} would then
vanish at all the indicated triples. After $y=x^a z^q$ the
leading $z$-degrees for the pairs $(\lambda,b)$ are distinct, equal
to $q\lambda+b$. Within each pair the leading coefficient is a
fixed nonzero polynomial times the corresponding combination
of the $x^l$. Hence the result is nonzero of $z$-degree $<nq$.

By \eqref{mx:covers} this combination remains nonzero in the
function field of the cover. The field has degree $nq$ over
$K(x)$ and its subfield generated by $x,y$ has degree $n$,
by the case $q=1$. To bound the degree of the resultant,
first take the norm down to this subfield. In this way we
avoid increasing the $x$-degree by $a$ times the full
$y$-degree. Take the product of $J(x,y,z)$ over
$z^q=x^{-a}y$ and multiply by $x^{a(q-1)}$. The result
$J_0(x,y)$ represents a nonzero multiple of the relative norm.
It is a polynomial with
\[
 \deg_x J_0\le q(h_q-1+L)+a(q-1),\qquad
 \deg_y J_0\le q(n-1)+q-1=nq-1,
\]
since before replacing $z^q$ by $x^{-a}y$ only powers
$z^{qj}$, $0\le j\le q-1$, occur in the product.
The nonzero polynomial $\operatorname{Res}_y(J_0,G_0)$ has degree
at most
\[
 n\big(q(h_q-1+L)+a(q-1)\big)+L(nq-1)<d.
\]
But $J_0(\alpha_i,\alpha_i^B)=0$ for every $i$, since
$z=\alpha_i^{B_q}$ occurs in the product defining $J_0$.
Thus the resultant vanishes at $d$ distinct points, a contradiction.

Complete these rows to a nonsingular matrix $V_q$ using
$d-nqh_q$ of the $R_l(P;T)$. Make the choice over $K$, once
for all embeddings. The number of supplementary rows satisfies
\[
 d-nqh_q\ll nq(L+q+1)\ll N^{1-998\delta}\le E,
\]
since $L/B\le N^{-1000\delta}$ and $q\le N^\delta$.

\subsection{One infinite place for all the covers}

Fix an infinite place $v$ of $K$. Hadamard's inequality gives
$2\log(|\det V_q|_v/A_v^d)\le d\log d\le d\log N$. By
\eqref{mx:chord}, the weighted mean of the nonnegative
differences from $d\log N$ is $O(\Delta)$. Since $K$ is fixed,
$n_v$ is bounded below. Consequently at this one place we have
\begin{equation}\label{mx:place}
  2\log\frac{|\det V_q|_v}{A_v^d}\ge d\log N-O(\Delta)
                  \qquad(1\le q\le Q).
\end{equation}

Omit for the moment the roots $\alpha$ of $H$ for which
$G(\alpha,Y)$ vanishes identically, at most $L$ in number.
For any other root the projective height of the coefficients
of $G(\alpha,Y)$ is at most $Lh(\alpha)+h_1(G)$. Applying
the local root bound at each place to $\alpha^B$ gives
\[
 B h(\alpha)\le L h(\alpha)+h_1(G)+\log 2 ,
\]
so $h(\alpha)\ll 1/B$. The remaining roots form a union of
orbits over $K$. On each orbit the mean of $|\log|\alpha|_v|$
is at most $2h(\alpha)/n_v$ by the product formula. Thus the
sum over all remaining roots is $O(d/B)$.

For the complex argument divide both $G$ and $V_q$ by $A_v$.
The coefficient sum of $G$ in absolute value is now one and
all entries of $V_q$ have modulus at most one. Every nonzero
coefficient of the normalized $G$ has modulus $\gg1$. Indeed
for each original coefficient $c\ne0$ the nonnegative quantities
$\log(A_w(G)/|c|_w)$ have weighted sum $h_1(G)$ over the places $w$.

We will need large minors of $V_q$ after a small number of
deletions. We may delete any prescribed $O(E)$ rows and choose the same
number of columns to delete so that the logarithm of the
absolute determinant drops by at most $O(E\log N)=o(d)$. Indeed,
expand along the prescribed rows. Both the number of terms
and the moduli of the deleted minors are at most $\exp(O(E\log N))$
by the binomial bound and Hadamard's inequality. The same
argument applies with columns prescribed. We first remove the
supplementary rows and later apply this observation once more
to the unindexed columns.

\subsection{Indexing the roots}

We now construct the index sets, independently of the cover.
Write $e(t)=\exp(2\pi\mathrm i t)$. The grid in the $x$-plane
consists of the points $e(k/B)$, $0\le k<B$. We use this
representative of $k$ whenever we reduce a grid index modulo $q$,
since $q$ need not divide $B$. The construction
has to tolerate ramification of the projection to $x$ and
large values of the different branches in $y$.

Put
\[
        w=N^{-40\delta}/L,\qquad
        u=w N^{-80\delta},\qquad
        \eta=w N^{-120\delta}.
\]
Partition the circle, parametrized by $x=e^{\mathrm i t}$, into
intervals of lengths between $w$ and $2w$, cutting at zero.
About each midpoint take the complex disc of radius $8w$.
The map $t\mapsto e^{\mathrm i t}$ is injective on each such
disc for large $N$, and their images have bounded overlap.

On the disc belonging to an interval $I$, all but $b_I$ of the
$n$ roots of $G_0(e^{\mathrm i t},y)$ can be taken as nonvanishing
holomorphic functions $y_i(t)$ with pairwise distinct values
throughout the disc, where
\begin{equation}\label{mx:bad}
                      \sum_I b_I\ll nL .
\end{equation}
Discarding every branch over a singular fibre would introduce
an extra factor of $n$.

To prove \eqref{mx:bad} use the nonzero polynomial
$R(x)=\operatorname{Res}_y(G_0,\partial_yG_0)$, of degree
at most $(2n-1)L$. At $x=x_0$ put $f=G_0(x_0,y)$, which
is not identically zero because the coefficients of $G_0$
as a polynomial in $y$ are coprime in $K[x]$.
Write $b=n-\deg f$ and $g=\deg\gcd(f,f')$. Then
$\operatorname{ord}_{x_0}R\ge b+g$.
In fact the image of the specialized Sylvester matrix consists
of polynomials of degree at most $2n-2-b$ divisible by
$\gcd(f,f')$. This bounds its rank by $2n-1-b-g$, so its
determinant vanishes to at least the asserted order, by
constant row operations making $b+g$ rows vanish at $x_0$.
At this fibre at most
\[
               b+2g+\mathbf 1_{f(0)=0}
\]
branches meet infinity, a multiple root or zero. Indeed each
multiplicity $e\ge2$ is at most $2(e-1)$. On a disc choose
a regular base point and paths to the exceptional fibres
(the zeros of $R(x)G_0(x,0)$ in the image of the disc),
with the associated small loops generating the fundamental
group of the punctured disc. Mark the branches meeting any
of these three events along the chosen paths. The count applies
to the germs at the base point since the roots in $\mathbb P^1$
of the degree-$n$ homogenization vary continuously as a multiset,
and the limit at each puncture has exactly $b$ roots at infinity.
An unmarked branch extends holomorphically across each puncture along the
chosen path by the implicit function theorem, and is fixed
by every generator. It is therefore single valued and extends
over the whole disc. The count follows by bounded overlap
and $\deg_x G_0(x,0)\le L$.

For such a branch on a disc let $A_{I,i}$ be the supremum
of $|\log|y_i||$ on the concentric disc of radius $4w$.
We claim
\begin{equation}\label{mx:sumlogs}
                    \sum_{I,i}A_{I,i}\ll 1/w .
\end{equation}
By the submean inequality applied to the absolute value
of a harmonic function, each supremum is bounded by
$O(w^{-2})$ times the integral over the larger disc.
For almost every $t$ in the strip $|\operatorname{Im}t|<8w$,
the sum of the absolute logarithms of all nonzero roots
of $G(e^{\mathrm i t},y)$ counted with multiplicities is at most
\[
  16Lw-\log|C_+(e^{\mathrm i t})|
                        -\log|C_-(e^{\mathrm i t})|.
\]
Here $C_\pm$ are the highest and lowest nonzero coefficient
polynomials in $y$. This follows from the Mahler measure
bound by the coefficient sum, applied also after reversal.
By Jensen's formula, the mean of $\log|C_\pm|$ on a horizontal
period is at least $\log |c_\pm|-8Lw$, hence bounded below
uniformly. Here $c_\pm$ is the first nonzero coefficient of
$C_\pm$ in increasing powers of $x$, and the cost of removing
its initial monomial is at most $8Lw$. Integration and bounded
overlap give
\eqref{mx:sumlogs}. The number of branches with
$A_{I,i}>N^{40\delta}$, summed over the discs, is
$O(L)$. Discard them.

Subdivide each interval into patches of lengths between
$u$ and $2u$. On each patch independently assign the remaining
branches distinct labels in $\{1,\ldots,n\}$. A label need
not follow analytic continuation across a patch boundary. We
make these choices once, before considering any $q$. For each label
present take a logarithm $g_i=\log y_i$ with imaginary part
at the patch midpoint of absolute value at most $\pi$.
In a $2u$-neighbourhood of the patch,
\[
 |g_i'|\ll N^{40\delta}/w,\qquad
 |\operatorname{Im}g_i|\le\pi+1,\qquad |g_i|\ll N^{40\delta}.
\]
The first assertion follows from the interior gradient estimate
for $\operatorname{Re}g_i$, and the second by integration.

Write $t_k=2\pi k/B$, $0\le k<B$. For every label present
at $t_k$ at distance at least $4\eta$ from patch endpoints,
solve
\begin{equation}\label{mx:grid}
       \mathrm i B t=g_i(t)+2\pi\mathrm i k,\qquad
                    \alpha=e^{\mathrm i t}.
\end{equation}
The contraction mapping theorem gives a unique solution in
the disc $|t-t_k|\le C_1 N^{40\delta}/B$ with fixed large
$C_1$, since $N^{40\delta}/B=o(\eta)$ and $g_i'=o(B)$.
These roots of $G_0(T,T^B)$ are distinct. Different patches
give disjoint real ranges, different labels on a patch have
distinct values, and on one branch the equation recovers $k$.
The number of unassigned or discarded pairs $(i,k)$ is
\[
          O\big(nL(Bw+1)+(n/u)(B\eta+1)\big)=O(E).
\]
Indeed the first term uses \eqref{mx:bad} and
\eqref{mx:sumlogs}, and the second counts the patch boundaries.
For the indicated size, use $Lw=N^{-40\delta}$,
$\eta/u=N^{-40\delta}$ and $(Bu)^{-1}\le N^{-880\delta}$.
We may additionally remove the roots where $G(\alpha,y)$
vanishes identically, at most $L$ distinct roots.

We have constructed at least $N-O(E)$ distinct roots of
$G_0(T,T^B)$, whose degree is at most $N+L$. Hence all but
$O(E)$ of the $d$ roots of $H$ have been indexed. Retain the
pairs giving roots of $H$ and let $\mathcal I_i$ be the set
of indices on label $i$. These sets are independent of $q$.
For the indexed roots write $\theta_\alpha=\operatorname{Re}t$
and $\rho_\alpha=|\log|\alpha||$. We have
\begin{equation}\label{mx:shifts}
       |\theta_\alpha-t_k|\ll 1/B,\qquad
                 \sum_{\alpha\ {\rm indexed}}\rho_\alpha\ll d/B .
\end{equation}
The first bound follows by taking imaginary parts in \eqref{mx:grid}
and the second from the height estimate above.

\subsection{Fourier approximation and separation of the sheets}

Put $P_*=\lceil L N^{300\delta}\rceil$. We record the
approximation needed twice below.

\begin{lemma}\label{mx:fourier}
Suppose that on each patch a function is given which is
holomorphic and bounded by $2$ on the $\eta$-neighbourhood
of that patch. There is a single Laurent polynomial $p$,
supported in $[-P_*,P_*]$ and bounded by $3$ on the unit
circle, such that $p(e^{\mathrm i t})$ approximates the given
function with error at most
\begin{equation}\label{mx:exp}
                           \exp(-N^{60\delta})
\end{equation}
on each patch $J$ whenever
$\operatorname{Re} t\in J$,
$\operatorname{dist}(\operatorname{Re} t,\partial J)\ge3\eta$
and $|\operatorname{Im} t|\le C_1 N^{40\delta}/B$.
\end{lemma}

\begin{proof}
Take $s=\lceil N^{70\delta}\rceil$ and use a periodic cutoff
equal to one at distances at least $2\eta$ from the
endpoints and zero at distances below $\eta$, with derivatives
of order $j\le s$ bounded by $(C_2s/\eta)^j$. Convolving
the indicator of distances at least $3\eta/2$ with $s+2$
normalized boxes of radius $\eta/(4(s+2))$ suffices, by
differentiating separate boxes in the distributional sense.
After multiplication by the cutoff, Cauchy's derivative
bounds and integration by parts give Fourier coefficients
at $l\ne0$ of size at most $C_3(C_3s/(\eta |l|))^s$.
Let $p$ be the Fourier truncation at $P_*$. The uniform
error for the product on the real line is at most
\[
 C_4 P_*\big(C_3s/(\eta P_*)\big)^s\le \exp(-3N^{60\delta}),
\]
since $P_*\eta/s\gg N^{70\delta}$ and $P_*\le B\le N$.
This gives the circle bound.

We pass to complex arguments by the maximum principle.
Fix $t_0$ real at distance at least $3\eta$ from patch
endpoints, put $t=t_0+z/P_*$ and denote the approximation
error there by $D(z)$. Since $1/P_*<\eta$, this error is
holomorphic on the closed unit disc. There $|D|\le 2+3e$,
since $|p(e^{\mathrm i t})|\le3e^{P_*|\operatorname{Im}t|}$
by the maximum principle applied to the ordinary polynomials
$X^{P_*}p(X^{\pm1})$. On the real diameter the cutoff is one.
For $|z|\le1$ and $\operatorname{Im}z\ge0$ the harmonic function
$U(z)=2\operatorname{Im}z+\operatorname{Re}(z^2)$ is nonnegative
on the diameter and at least one on the semicircle. Thus, with
$A=3N^{60\delta}$,
\[
            \log|D(z)|\le -A+(A+\log(2+3e))U(z).
\]
At the required imaginary arguments
$|z|\le C_1 P_*N^{40\delta}/B=o(1)$, so this gives
\eqref{mx:exp}. Reflect the barrier for the lower half-disc.
\end{proof}

Fix $1\le q\le Q$ and write $a=a_q$.
For an indexed root from $(i,k)$ let $h$ be the residue of
$k$ in $\{0,\ldots,q-1\}$. For this cover we group the
points by the pairs $(i,h)$, called sheets
(Figure~\ref{mx:fig}).
Equation \eqref{mx:grid} gives
\[
       \alpha^{B_q}=e(h/q)
              \exp\big((g_i(t)-\mathrm i a t)/q\big).
\]
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\footnotesize,line cap=round]
\draw[ink!60] (0,0) circle (1.28cm);
\node[ink] at (0,0) {$B=14$};
\foreach \h/\col in {0/accent,1/rust,2/ink}{
 \node[anchor=east,text=\col] at (3.5,{1-\h}) {$h=\h$};
 \draw[\col!45] (3.7,{1-\h}) -- (9.4,{1-\h});
}
\foreach \k/\h/\col in
 {0/0/accent,1/1/rust,2/2/ink,3/0/accent,4/1/rust,5/2/ink,
  6/0/accent,7/1/rust,8/2/ink,9/0/accent,10/1/rust,11/2/ink,
  12/0/accent,13/1/rust}{
 \coordinate (c) at ({360*\k/14}:1.28);
 \coordinate (r) at ({3.95+.4*\k},{1-\h});
 \node[text=\col] at ({360*\k/14}:1.61) {\k};
 \node[text=\col,above=2.7pt,inner sep=1pt] at (r) {\k};
 \foreach \pt in {c,r}{
  \ifcase\h
   \fill[\col] (\pt) circle (2.15pt);
  \or
   \fill[\col] (\pt) ++(-2pt,-2pt) rectangle ++(4pt,4pt);
  \or
   \fill[\col] (\pt) ++(0,2.8pt) -- ++(-2.6pt,-4.6pt)
        -- ++(5.2pt,0) -- cycle;
  \fi
 }
}
\draw[->,ink!70] (1.89,0) -- (2.25,0);
\end{tikzpicture}
\caption{One label on the grid, with $B=14$ and $q=3$.
The three rows collect indices $k$ with the same value of
$e(k/q)$. Here $B=3\cdot4+2$, so the rows have unequal lengths
even before restricting to the roots of $H$.}
\label{mx:fig}
\end{figure}

On each patch with label $i$ form the function
\[
       f_{b\lambda i}(t)=\exp\big(b(g_i(t)-\mathrm i a t)/q\big)
                     F_\lambda(e^{\mathrm i t},y_i(t)),
\]
and use zero on patches without that label.
These functions are holomorphic and uniformly bounded in
the required neighbourhoods. Indeed the magnitude from the
power of $y_i$ is controlled by using \eqref{mx:trunc}
when $|y_i|\le1$ and the complementary expression when
$|y_i|>1$, since $0\le b/q<1$. The remaining factors
cost at most $e^{(L+q)\eta}\le2$ for large $N$, and the
coefficients of $G$ have absolute sum one.
Let $p_{b\lambda i}$ be the approximants from Lemma~\ref{mx:fourier}.

\paragraph{Passing to a Gram determinant.}
On a fixed sheet the dependence of a row on a point $\alpha$
is now, up to a small error, a short Laurent polynomial in
$\alpha$ times $\alpha^l$. This is where the extra powers
of $z$ in \eqref{mx:basis} enter the argument. The coefficients
depend on the sheet through $e(bh/q)$, so one can separate
the sheets without enlarging the range of $l$ by a factor of $q$.

From the minor of $V_q$ retained after \eqref{mx:place}
remove the remaining unindexed columns by expansion in minors.
All its surviving entries admit the approximations
\begin{equation}\label{mx:approx}
                    \alpha^l e(bh/q)p_{b\lambda i}(\alpha).
\end{equation}
The entrywise error is at most $\exp(-N^{60\delta}/2)$
as $l\ll B$ and $|\operatorname{Im}t|\ll N^{40\delta}/B$.
Thus the approximations are uniformly bounded, since the
original entries are. A square submatrix of \eqref{mx:approx}
of size $d'=d-O(E)$ still has absolute determinant at least
$\exp(\tfrac12 d\log N-O(\Delta))$. Indeed expand the
exact determinant by multilinearity in its columns, choosing
either the approximation or the error in each column. Hadamard's
inequality bounds the total modulus of the terms with more
than $E$ error columns by
\[
    \exp\big(O(d\log N)-\tfrac12 E N^{60\delta}\big).
\]
This is negligible compared with the lower bound for the exact
determinant, since $\Delta=o(d\log N)$ and
$E N^{60\delta}=N^{1+30\delta}$.
Among the at most $2^d$ remaining terms keep one of maximal
modulus and expand along its error columns. These two steps
cost $O(d+E\log N)=O(\Delta)$ in the logarithm.

Write $m_q=h_q+2P_*$. On the retained columns take the rectangular
matrix $W$ with rows $(i,h,l)$, $-P_*\le l<h_q+P_*$. Its entries
on a column belonging to sheet $(i,h)$ are $\alpha^l$ in rows
of the same sheet and zero in all other rows. The retained
square matrix of approximations is $UW$. In the row of $U$
corresponding to $(l,b,\lambda)$ the entry at $(i,h,l+j)$ is
$e(bh/q)[x^j]p_{b\lambda i}$ for $|j|\le P_*$, with zeros elsewhere.
Hence each row has squared Euclidean norm
\[
      q\sum_{i=1}^n \sum_{|j|\le P_*}
                          \big|[x^j]p_{b\lambda i}\big|^2\ll nq
\]
by Parseval and the circle bound.
By Cauchy--Binet, Cauchy--Schwarz and Hadamard,
\[
       |\det(UW)|^2\le\det(UU^*)\det(W^*W)
                        \le (9nq)^{d'}\det(W^*W).
\]
Consequently, since $N=nB$, we have
\begin{equation}\label{mx:gram}
       \log\det(W^*W)\ge d'\log(B/q)-O(\Delta).
\end{equation}
In particular each sheet has at most $m_q$ retained columns.
Here $m_q\asymp d/(nq)$ and $nq m_q=d+O(E)$ since
$nqP_*\ll N^{1-699\delta}$.
The factor $n$ in the squared row norm accounts for the
passage from $N$ to $B$ in \eqref{mx:gram}.

Shift all powers of $W$ to the range $0,\ldots,m_q-1$.
The cost in \eqref{mx:gram} is at most
$2P_*\sum_\alpha\rho_\alpha=O(d)$ by \eqref{mx:shifts}.
On each sheet complete to a square Vandermonde matrix by
adding points on the unit circle maximizing its absolute
determinant. If $r$ points must be added to a block $W_0$ of the shifted
matrix, the average over $r$ independent uniform points is
\[
        \int|\det V_{i,h}|^2=r!\det(W_0^*W_0),
\]
where $V_{i,h}$ denotes the completed Vandermonde matrix.
Indeed, expand along the new columns. Distinct choices of rows
give orthogonal alternants, each with squared norm $r!$, and
Cauchy--Binet sums the remaining squared minors.
The added points on each sheet are mutually separated in angle
by $\gg 1/m_q$. Indeed, as a polynomial $p$ in one added
point the determinant has degree below $m_q$, attains its
maximum modulus on the circle at that point and vanishes at
each of the other added points. On $|z|\le1+1/m_q$ we have
$|p(z)|\le e\max_{|w|=1}|p(w)|$ by the maximum principle
applied also to the reversed polynomial. Cauchy's derivative
bound on the unit circle gives the separation.

Since $nq m_q-d'=O(E)$, there are $O(E)$ added and omitted
points in total.
Writing $d_i=|\mathcal I_i|$, we obtain
\begin{align}
      \sum_{i,h}\log|\det V_{i,h}|^2
        &\ge nq m_q\log(B/q)-O(\Delta),\label{mx:completed}\\
      \sum_{i=1}^n |d_i-d/n|&\ll E .\label{mx:counts}
\end{align}
For the first assertion use $E\log N=o(d)$ in
\eqref{mx:gram}. For the second, the completed count on each
label is $qm_q$ and $n|qm_q-d/n|\ll E$. The retained columns
and the completions may depend on $q$, whereas the $d_i$
always refer to the same index sets.

\subsection{Logarithmic energy on the grid}

We use the Fourier expansion of the logarithmic kernel on the
circle. For the relation between this expansion and angular
equidistribution of polynomial roots see, for example,
\cite{Sound19}. Here we need a quadratic estimate on each
sheet, including frequencies comparable with the size of the
grid on that sheet.

For a point $\alpha$ on a completed sheet take its argument
$\theta_\alpha$ and put $u_\alpha=\exp(-\rho_\alpha)$, with
$\rho_\alpha=0$ for added points. Write
\[
        Z_{i,h,j}=\sum_{\alpha\ {\rm on}\ (i,h)}
                u_\alpha^{|j|}\exp(\mathrm i j\theta_\alpha),
            \qquad M_q=B/q.
\]
We first have
\begin{equation}\label{mx:energy}
    \sum_{i,h}\sum_{1\le |j|\le 3M_q}
                            \frac{|Z_{i,h,j}|^2}{|j|}\ll\Delta.
\end{equation}
In fact for $s=\exp(-1/M_q)$ the sum on one sheet over all
positive $j$ with weights $s^{2j}/j$ is
\[
          -\sum_{\alpha,\beta}\log
                |1-s^2u_\alpha u_\beta
                            e^{\mathrm i(\theta_\alpha-\theta_\beta)}|.
\]
The diagonal is at most $m_q\log M_q+O(m_q)$. Off the diagonal
use $|1-s^2z|\ge s|1-z|$ for $|z|\le1$ and
\[
 |\alpha-\beta|\le \max(1,|\alpha|)\max(1,|\beta|)
      |1-u_\alpha u_\beta e^{\mathrm i(\theta_\alpha-\theta_\beta)}|.
\]
In the latter inequality there is equality when the moduli
are on opposite sides of one. Otherwise, after division by the
two maxima and squaring, the difference between the right and
left sides is $(1-u_\alpha^2)(1-u_\beta^2)\ge0$.
Thus the off-diagonal terms
over all sheets are at most the negative of the left side of
\eqref{mx:completed}, plus
\[
        O\left(nq m_q^2/M_q + m_q\sum_\alpha\rho_\alpha\right)
          =O(d).
\]
The main term $nqm_q\log M_q$ from the diagonal cancels
against \eqref{mx:completed}. This proves \eqref{mx:energy},
since $s^{2j}\ge e^{-6}$ for $1\le j\le3M_q$, and negative
frequencies are obtained by conjugation.

Replace each original point in these sums by the grid point
$e(k/B)$, leaving added points unchanged. Denote the new sums
by $Z'_{i,h,j}$. We claim that \eqref{mx:energy} holds for
these sums too. We give a dual estimate to treat the radial
errors using only the first power of $\rho_\alpha$.

For any angles with bounded occupancy on every arc of length
$1/M_q$, a trigonometric polynomial $f$ of degree at most $3M_q$
satisfies
\begin{equation}\label{mx:ls}
       \sum_\theta|f(\theta)|^2
             \ll M_q\int_0^{2\pi}|f(t)|^2\,dt .
\end{equation}
Indeed bound each squared value by its mean on an arc of
length $1/M_q$ about it plus the integral of $2|ff'|$ there,
and sum using Cauchy--Schwarz and Parseval. On one sheet the
grid indices have a prescribed residue modulo $q$, so their
angles have bounded occupancy, even across the cut at zero.
The same holds for the $\theta_\alpha$ by \eqref{mx:shifts},
and separately for the added points by their separation and
$m_q\ll M_q$.

On a fixed sheet take $f(z)=\sum_{1\le j\le 3M_q}a_j z^j$.
Join $e(k/B)$ to $e^{\mathrm i\theta_\alpha}$ along the unit
circle and then move radially to $u_\alpha e^{\mathrm i\theta_\alpha}$.
The total length $L_{i,h}$ of these paths over original points
is $O(\sum_{\alpha\ {\rm original\ on}\ (i,h)}
(1/B+\rho_\alpha))$. The circular arcs have bounded overlap,
so the sum of integrals of $|f'|^2$ along them is at most
$O(M_q\sum_j j |a_j|^2)$ by Parseval. On radial segments,
extend the integrals to $0\le r\le1$. At each radius apply
\eqref{mx:ls} to $f'(r e^{\mathrm i t})$ and then integrate
in $r$. This gives the same bound because
$\int_0^1 r^{2j-2}\,dr=1/(2j-1)$. Cauchy--Schwarz along the
paths therefore yields
\[
 \left|\sum_j a_j(Z_{i,h,j}-Z'_{i,h,j})\right|^2
           \ll L_{i,h}M_q\sum_j j|a_j|^2 .
\]
By duality this bounds the squared errors with weights
$1/j$ by $O(L_{i,h}M_q)$. Summing gives $O(d)$ by
\eqref{mx:shifts}, proving the claim.

\subsection{Rational frequencies}

Define the grid sums and their transforms by
\begin{align*}
 S_i(l)&=\sum_{k\in\mathcal I_i} e(lk/B),\\
 T_{i,b,j}&=\sum_{k\in\mathcal I_i} e(bk/q+jk/B),\\
 T'_{i,b,j}&=\sum_{h=0}^{q-1}e(bh/q)Z'_{i,h,j},
                  \qquad 0\le b<q.
\end{align*}
Fourier orthogonality in $h$ gives
\begin{align}
 \frac1q\sum_{i,b}\sum_{1\le|j|\le 3M_q}
                 \frac{|T'_{i,b,j}|^2}{|j|}
       &\ll\Delta,\label{mx:gain}\\
 \sum_{i,b}\sum_{|j|\le 3M_q}|T_{i,b,j}-T'_{i,b,j}|^2
       &\ll B E.\label{mx:loss}
\end{align}
The first bound is \eqref{mx:energy} for $Z'$. For the second,
the difference on a sheet consists of omitted grid points and
added circle points with opposite signs. The dual of
\eqref{mx:ls}, applied separately to the two sets, bounds its
squared norm over $j$ by $O(M_q)$ times their total cardinality.
Orthogonality contributes $q$, so summing costs $O(qM_qE)$.
We also have $T'_{i,b,0}=0$ for $1\le b<q$ since all sheets
have the same completed count.

\paragraph{Rounding the frequencies.}
The desired integer frequencies differ from $bB/q+j$ by
$-ba_q/q$. Apply Lemma~\ref{mx:fourier} to
$\exp(-\mathrm i b a_q t/q)$, using the constant one for $b=0$.
The hypotheses hold since $q\eta=o(1)$, and the grid angles
used are away from patch endpoints. Writing $c_{b,l}$ for
the Laurent coefficients gives
\begin{equation}\label{mx:round}
    S_i(bB_q+j)=\sum_{|l|\le P_*}c_{b,l}T_{i,b,j+l}
                  +O\big(B\exp(-N^{60\delta})\big).
\end{equation}
Each convolution has bounded operator norm on $\ell^2(\mathbb Z)$
by Parseval and the circle bound. For $|j|\le M_q$ only
inputs of index at most $3M_q$ in absolute value occur, since
$P_*=o(M_q)$. Apply the bound to $T-T'$ truncated to these
inputs. By \eqref{mx:loss}, replacing $T$ by $T'$ costs $O(BE)$
in total squared error over $i,b,j$.

For $B N^{-6\delta}\le j\le B/(2q)$ this error after weighting
by $1/(qj)$ is $O(N^{6\delta}E)=o(d)$. For the main term apply
the convolution bound separately on dyadic ranges $J\le j<2J$
starting at $B N^{-6\delta}$. Since $P_*=o(B N^{-6\delta})$,
each uses only inputs in $[J/2,3J]$. The weight on the
output range is comparable to $1/(qJ)$, so the contribution
there is bounded by a constant times
\[
 \sum_{i,b}\sum_{J/2\le j'\le3J}
                   \frac{|T'_{i,b,j'}|^2}{qj'} .
\]
The enlarged intervals have bounded overlap. Thus \eqref{mx:gain} gives
\begin{equation}\label{mx:minor}
       \sum_{i,b}
          \sum_{B N^{-6\delta}\le j\le B/(2q)}
                 \frac{|S_i(bB_q+j)|^2}{qj}\ll\Delta .
\end{equation}

\paragraph{Small denominators.}
For $1\le l<B$ with $\|ql/B\|_{\mathbb R/\mathbb Z}\le 1/Q$,
write $l=bB_q+j\pmod B$ with $0\le b<q$ and
$|j|\le B/(qQ)+q$. Near $B$ use $b=0$ and $j=l-B$.
Since $q+P_*=o(B/(qQ))$, only inputs of magnitude at most
$2B/(qQ)$ are needed in \eqref{mx:round}. The zero input
for $T'$ is absent by $T'_{i,b,0}=0$ for $b\ne0$ and the
identity convolution for $b=0$, in which case $j\ne0$.
For every nonzero input index $j'$ in this range,
$q|j'|\le2B/Q$. Thus \eqref{mx:gain} and the convolution bound
give
\[
 \sum_i\sum_{\substack{1\le l<B\\
             \|ql/B\|_{\mathbb R/\mathbb Z}\le1/Q}}
                |S_i(l)|^2\ll BE+B\Delta/Q .
\]
The sum over $q\le Q^{1/4}$ is
$O(BEQ^{1/4}+B\Delta/Q^{3/4})=o(dB/\log N)$.

\paragraph{The harmonic sum.}
For each remaining $1\le l<B$, Dirichlet approximation gives
coprime $b_0,q_0$ such that
\[
      Q^{1/4}<q_0\le Q,\qquad
                |l/B-b_0/q_0|\le 1/(q_0 Q).
\]
For $1\le q\le Q$, the number $ql/B$ differs from
$qb_0/q_0$ by at most $1/q_0$. In each full block of $q_0$
consecutive $q$ the fractional parts of $qb_0/q_0$ run through
$v/q_0$ for $0\le v<q_0$. Use $4\le v\le q_0/4$ and set
$b=\lfloor ql/B\rfloor$, $j=l-bB_q$. In particular
\[
        j=\frac Bq\left\{\frac{ql}{B}\right\}
                     +\frac{ba_q}{q},
\]
where braces denote fractional part. Since $v/q_0$ is at least
$4/q_0$ and at most $1/4$, the approximation error cannot
carry the fractional part across an integer. Thus $0\le b<q$ and
\[
       \frac{B(v-1)}{q q_0}\le j\le
                       \frac{B(v+1)}{q q_0}+q .
\]
Here $j\ge3B/Q^2\ge BN^{-6\delta}$, and
$q^2q_0\le Q^3=o(B)$ ensures $j\le B/(2q)$ for large $N$.
Thus these terms occur in \eqref{mx:minor} with
$1/(qj)\gg q_0/(Bv)$. Summing over
$v$ and then the $\lfloor Q/q_0\rfloor$ full blocks gives
a total weight $\gg Q\log Q/B$ at this $l$, since
$\log q_0>\tfrac14\log Q$ and $\lfloor Q/q_0\rfloor\ge Q/(2q_0)$.
The sum of the right sides of \eqref{mx:minor} over $q$ is
$O(Q\Delta)$. Each pair $(b,j)$ at a given
$q$ specifies just one frequency modulo $B$, so we may sum
the weight bound over all remaining $l$. Restoring the small
denominators and applying Parseval gives
\[
 \sum_i d_i(B-d_i)=\sum_i\sum_{l=1}^{B-1}|S_i(l)|^2
           \ll \frac{B\Delta}{\log Q}=o(dB),
\]
since $\log Q\sim\delta\log N$. On the other hand, by
\eqref{mx:counts} and $0\le d_i,d/n\le B$,
\[
        \sum_i d_i(B-d_i)=dB\left(1-\frac{d}{nB}\right)+O(BE).
\]
As $E=o(d)$ this gives $d\sim nB$, proving
Theorem~\ref{mx:th}.\hfill$\square$

\section{A polynomial bound in the toric Bertini theorem}
\label{eff:sec}

The discriminant estimate of Theorem~\ref{mx:th} requires
irreducibility on a family of cyclic covers whose degrees grow
with the exponents. To construct them we need to know how large
the exceptional subtori in a toric Bertini theorem can be.

Suppose that a finite cover of a torus stays irreducible under
every isogeny. Zannier \cite[Theorem~3]{Zan} found a finite union
of proper subtori with the following property. If a subtorus
$H$ is not contained in the union, then the inverse image of
$\theta H$ is irreducible for every torsion point $\theta$.
Fuchs, Mantova and Zannier \cite[Theorem~1.5 and its addendum]{FMZ}
treated arbitrary translates and showed that for a monic equation
the exceptional subtori can be chosen in terms of its degree alone.
For the role of isogenies when the pullback hypothesis fails,
see Amoroso and Sombra \cite[Theorems~1.4 and~3.4]{AS}.
For finite dominant projections of subvarieties of tori with the
same pullback property in arbitrary characteristic, Gandini
et al.~\cite[Theorem~1.1]{Trop} obtain the conclusion for all
translates of a dense set of $r$-dimensional subtori in the
Grassmannian, for each $r$ strictly between zero and the base
dimension.

For monic equations we give a polynomial bound for the
exceptional directions. If the equation becomes reducible on
a translate of $H$, then $H$ lies in the kernel of a nonzero
character whose norm is bounded polynomially in the degree,
with the number of variables fixed.
For an integral $m\times r$
matrix $A$, $r\ge1$, recall that $\nu(A)$ is the least sup norm of
a nonzero integral $v$ with $v^tA=0$, or $+\infty$ if there is none.
We use the exponents
\[
 C_1=1,\qquad C_m=20m^3(4C_{m-1}+2m+10)\quad(m\ge2).
\]

\begin{theorem}[Toric Bertini with a degree bound]\label{eff:bert}
Let $D\ge2$ be an integer. Let
$P\in\mathbb C[\mathbf Y^{\pm1}][Z]$, in $m$ base variables,
be monic of degree $1\le d\le D$ in $Z$, with all base exponents
of sup norm at most $D$. Assume the pullback property
\begin{equation}\label{eff:pb}
 P(\mathbf Y^h,Z)\ \text{is irreducible in }\mathbb C(\mathbf Y)[Z]
 \quad\text{for every integer }h\ge1.
\end{equation}
If $\nu(A)>D^{C_m}$, then for every $\xi\in(\mathbb C^\times)^m$
the polynomial $P(\xi\mathbf x^A,Z)$ is irreducible in
$\mathbb C(\mathbf x)[Z]$.
\end{theorem}

In \eqref{eff:pb} powers are coordinatewise. It suffices to test
$h=d$ \cite[Proposition~2.1]{Zan}, as will also follow from
the first part of the proof of Lemma~\ref{eff:descent}.
Condition~\eqref{eff:pb} gives irreducibility under every
nonsingular integral monomial map,
since one may compose with the adjugate and, if necessary, invert
all the variables. Translations preserve \eqref{eff:pb} by
taking $h$th roots of the translating coordinates. It suffices
to prove the theorem for a single column $c$ and $\xi=1$.
Indeed, choose $b\in\mathbb Z^r$ so that $c=Ab$ avoids all
relations of norm at most $D^{C_m}$, by avoiding finitely many
proper hyperplanes in $b$. A monic factorization over
$\mathbb C(\mathbf x)$ has Laurent coefficients by integral
closedness, so persists under $\mathbf x=t^b$.

For a nonmonic equation $P=\sum_{i=0}^d a_i Z^i$, with
$a=a_d\ne0$, replace $P$ by
\[
            a^{d-1}P(\mathbf Y,Z/a)
                 =Z^d+\sum_{i<d} a_i a^{d-1-i}Z^i .
\]
The new base exponents have norm at most $dD\le D^2$.
Under the resulting bound on $\nu(A)$ the terms of $a$
remain distinct upon specialization. Thus the change of
variable is invertible over the function field both before
and after specialization.

The proof proceeds by induction on $m$. We first transfer the result
in dimension $m-1$ to an arbitrary field of characteristic zero,
so that we can keep one base coordinate free. This leaves a
cover of a surface and a graph $z=y^B$. If the cover splits on
the graph, the Hodge index theorem forces the graph to have
many contacts with the discriminant. Each such contact satisfies
two independent equations in the original torus. Counting
their solutions on the given line will give the required bound.

\subsection{Descent over a field of characteristic zero}

A full-rank sublattice of $\mathbb Z^s$ specifies a monomial
map up to an automorphism of the source. We represent it by a
matrix whose columns form a basis.

\begin{lemma}\label{eff:descent}
Suppose Theorem~\ref{eff:bert} holds in base dimension $s$.
Let $K$ be a field of characteristic zero and let
$P\in K[\mathbf Y^{\pm1}][Z]$ be monic with the same size bounds
in $s$ base variables, without assuming \eqref{eff:pb}.
For an integral $s\times r$ matrix $A$, let $L$ be a basis matrix such that
\[
 L\mathbb Z^s=d\mathbb Z^s+A\mathbb Z^r.
\]
If $\nu(A)>(2D)^{2C_s+4}$, then $P(\mathbf x^A,Z)$ is
irreducible over $K(\mathbf x)$ if and only if
$P(\mathbf Y^L,Z)$ is irreducible over $K(\mathbf Y)$.
\end{lemma}

\begin{proof}
A factorization for $L$ persists for $A$, since $L^{-1}A$
is integral and monic factors have Laurent coefficients.
Conversely assume irreducibility for $L$, which implies
irreducibility of $P$ over $K(\mathbf Y)$. We first separate
the possible geometric splitting under power maps from the
action of the field of definition.

We claim that every monic irreducible factor of
$P(\mathbf Y^d,Z)$ over $\overline K(\mathbf Y)$ satisfies
\eqref{eff:pb} over $\overline K$. Choose $h$ maximizing the
number $l$ of geometric factors of $P(\mathbf Y^h,Z)$.
These factors are distinct by separability and have Laurent
coefficients. The group generated by $\operatorname{Gal}(\overline K/K)$
and the substitutions $\mathbf Y\mapsto\omega\mathbf Y$,
$\omega\in\mu_h^s$, acts transitively on them. Otherwise a
proper orbit product descends to a factor of $P$ over $K$,
since it has coefficients in $K[\mathbf Y^{\pm h}]$.
The $l$ factors have equal degree, so $l\mid d$. The normal
subgroup $\mu_h^s$ has orbits of a common size $b\mid l$.
It acts on each orbit through a quotient of order $b$, since
it is abelian. Its $b$th powers therefore fix each factor.
Consequently every base exponent in every factor is divisible
by $h/\gcd(h,b)$. The factorization descends to the power
$\gcd(h,b)$, which divides $d$. Pulling it back to the power
$d$ gives at least $l$ factors, hence exactly $l$. Any further
splitting under a power map would contradict maximality.

Each factor at $d$ has base exponents of norm at most $dD$,
since the coordinatewise maxima add in a product and are
nonnegative for monic factors, and the minima behave similarly. By Theorem~\ref{eff:bert} these factors remain
irreducible over $\overline K(\mathbf x)$ at $\mathbf Y=\mathbf x^A$.
Indeed the geometric theorem transfers to any algebraically
closed field of characteristic zero by embedding a finitely
generated field of coefficients in $\mathbb C$ and using the
invariance of absolute irreducibility under extension of
algebraically closed fields. The factors stay distinct since the
discriminant of $P(\mathbf Y^d,Z)$ is nonzero and its exponents
have norm at most $2d^2D$. In fact the hypothesis gives both
$\nu(A)>(dD)^{C_s}$ and $\nu(A)>4d^2D$, so distinct discriminant
exponents cannot coalesce.

We need only those deck transformations that come from the
source torus. We claim that the substitutions
$\mathbf Y\mapsto\zeta^A\mathbf Y$, $\zeta\in\mu_d^r$, together
with Galois, still act transitively on the geometric factors at $d$. Indeed, put
$J=dL^{-1}$, an integral matrix. A monomial of exponent $u$ is
fixed by these substitutions precisely when
\[
 u^tA\equiv0\pmod d
 \quad\Longleftrightarrow\quad
 u^tL\equiv0\pmod d
 \quad\Longleftrightarrow\quad u\in J^t\mathbb Z^s .
\]
Thus in the variables $\mathbf U=\mathbf Y^J$ an orbit product
and its complementary product have coefficients in
$K[\mathbf U^{\pm1}]$. Their product is $P(\mathbf U^L,Z)$,
since $LJ=dI_s$. The assumed irreducibility proves transitivity.
Upon specialization these substitutions are induced by
$\mathbf x\mapsto\zeta\mathbf x$. A proper monic factor of
$P(\mathbf x^A,Z)$ over $K(\mathbf x)$, pulled back by
$\mathbf x\mapsto\mathbf x^d$, would give a nonempty proper
invariant subset of the specialized factors, a contradiction.
\end{proof}

\subsection{Intersections on a normal surface}

The graph $z=y^B$ meets the toric boundary at just two points.
Resolving these two contacts makes the graph have square zero.
A single unramified sheet over one corner then supplies $B$
orthogonal directions in the intersection pairing.

\begin{lemma}\label{eff:surface}
Let $P_0\in\mathbb C[y^{\pm1},z^{\pm1}][Z]$ be monic,
irreducible over $\mathbb C(y,z)$, of degree $d\ge2$ in $Z$.
Suppose its discriminant $\Delta_0$ is a Laurent monomial
times an analytic unit near each of $(0,0)$ and $(\infty,\infty)$
in $\mathbb P^1\times\mathbb P^1$, using reciprocal coordinates
at the second corner. Suppose also that the normalization in
the function field of $P_0$ has a sheet mapping isomorphically
onto an analytic neighbourhood of $(0,0)$.

Let $B\ge1$ be an integer with $\Delta_0(y,y^B)\ne0$. Write
$\Sigma$ for the set of $t\in\mathbb C^\times$ such that
$(t,t^B)$ is a singular point of the reduced discriminant
curve or a point of tangency of the graph with its smooth locus.
If $P_0(y,y^B,Z)$ is reducible over $\mathbb C(y)$, then
\begin{equation}\label{eff:obstruction}
 \frac{B}{d(d-1)}
 \ \le\ \frac12\sum_{t\in\Sigma}\operatorname{ord}_t\Delta_0(y,y^B).
\end{equation}
\end{lemma}

\begin{proof}
Blow up $B$ times above each corner, each time at the point
of the strict transform of the graph. Write $T$ for the
resulting surface and $L$ for the final strict transform.
After $j$ blowups at the first corner the equation in the
chart $(y,z/y^j)$ is $z/y^j=y^{B-j}$. The reciprocal coordinates
give the same calculation at the other corner. Thus $L$ meets
the boundary transversely in two smooth points of the boundary.
Figure~\ref{fig:blowups} shows the first corner when $B=3$.
The original graph has bidegree $(B,1)$ and square $2B$.
Each blowup subtracts one from its square, so $L^2=0$. For the
\emph{total} transforms $\eta_1,\ldots,\eta_B$ of the successive
exceptional curves at the first corner we have
\[
 \eta_i\cdot\eta_j=-\delta_{ij},\qquad L\cdot\eta_i=1 .
\]

\begin{figure}[tb]
\centering
\begin{tikzpicture}[font=\footnotesize,>=Stealth,line cap=round]
\begin{scope}[x=3cm,y=2.25cm]
 \draw[->,ink] (-.08,0)--(1.28,0) node[right] {$y$};
 \draw[->,ink] (0,-.1)--(0,1.29) node[above] {$z$};
 \draw[very thick,accent,domain=0:1.055,samples=45,smooth,variable=\t] plot(\t,{\t*\t*\t});
 \node[accent] at (.46,.73) {$z=y^3$};
 \fill[rust] (0,0) circle (2.1pt);
 \node[below] at (.55,-.08) {Before blowing up};
\end{scope}
\draw[->,ink!55] (4.32,1.05)--(5.14,1.05);
\begin{scope}[shift={(5.8,.85)},x=1.66cm,y=1.55cm]
 \draw[ink,thick] (0,0)--(4,0);
 \draw[accent,very thick] (3,0)--(3,1);
 \foreach \i in {1,2,3}{
    \fill[rust] (\i,0) circle (2.45pt);
    \node[below=3pt] at (\i,0) {$E'_{\i}$};
 }
 \foreach \i/\n in {1/2,2/2}
     \node[above=2.5pt] at (\i,0) {$-\n$};
 \node[above right=2pt] at (3,0) {$-1$};
 \foreach \i in {0,4} \draw[fill=white,ink,thick] (\i,0) circle(2.5pt);
 \node[below=3pt] at (0,0) {$y=0$};
 \node[below=3pt] at (4,0) {$z=0$};
 \fill[accent] (3,1) circle (2.5pt);
 \node[above=2pt,accent] at (3,1) {$L$};
 \node at (2,-.86) {Intersections above the first corner};
\end{scope}
\end{tikzpicture}
\caption{The three blowups for $B=3$. The vertices on the right
represent strict transforms. Edges indicate transverse intersections.
The graph meets $E'_3$ at $z/y^3=1$. The orthogonal classes in
the proof are the total transforms $\eta_i=E'_i+\cdots+E'_3$.}
\label{fig:blowups}
\end{figure}

Let $\pi:S\to T$ be the normalization in the degree-$d$
function field of $P_0$. This is a finite map of projective
surfaces. Near either boundary point of $L$ the cover is
unramified off the boundary. Off that divisor we are
in the torus, where $\Delta_0$ does not vanish near the
corner. The same local situation holds at a transverse
intersection with the smooth locus of the reduced discriminant
in the torus. In each case choose analytic coordinates $(u,v)$
so that the divisor is $u=0$ and $L$ is $v=0$. The complement of $u=0$
in a small bidisc has fundamental group $\Z$, so each connected
cover of it is given by $(u',v)\mapsto((u')^e,v)$ for some $e$.
This model extends across $u=0$ and is normal. By the
Grauert--Remmert theorem \cite[Exp.~XII, nos.~5.3--5.4]{SGA}
it is the unique finite normal extension of that cover.
In this model the inverse image of $L$ is still given by
$v=0$. Thus $D_L=\pi^*L$ is smooth away from the fibres over
$\Sigma$.

At the generic point of $L$ the monic algebra is \'etale
because $\Delta_0(y,y^B)\ne0$. It is therefore already normal
there. As $\pi$ is finite, every prime component of $D_L$
dominates $L$ and occurs with multiplicity one. Consequently
a factorization into two nonconstant monic factors
\[
 P_0(y,y^B,Z)=f_1(y,Z)f_2(y,Z)
\]
gives a decomposition $D_L=P_1+P_2$ into effective Weil
divisors without common components, of degrees $\deg_Z f_1$
and $\deg_Z f_2$ over $L$.

The given trivial sheet over the first corner remains a
disjoint sheet over the inverse image of a small bidisc in
$T$. Indeed the identity cover there extends the trivial
cover off the boundary, so uniqueness of normal extension
applies again. Write $E_i$ for the copy of $\eta_i$ on this
sheet. These compact analytic divisors are algebraic by
Chow's theorem and Cartier because they lie in the smooth locus.
In particular $E_i\cdot E_j=-\delta_{ij}$ and $\pi_*E_i=\eta_i$.
The union of their supports meets $D_L$ in just one point,
where $D_L$ is smooth. Number the two parts so this point
lies on $P_2$. Then $E_i\cdot P_1=0$ for every $i$.

We use Mumford's intersection pairing for Weil divisors on
the normal projective surface $S$ \cite[Section~II(b), pp.~17--18]{Mum}.
On a resolution the numerical pullback is the strict transform
plus the unique exceptional rational divisor making the sum
orthogonal to the exceptional curves. For an effective divisor
the correction is effective, since the exceptional intersection
matrix is negative definite with nonnegative off-diagonal entries.
Indeed, if $M$ is the negative of that matrix and $Mx\ge0$,
write $x=x_+-x_-$ with disjoint nonnegative parts. Then
$0\le x_-^tMx\le-x_-^tMx_-$, so $x_-=0$.
Thus two effective divisors with no common
component have nonnegative local intersections, computed with
the numerical pullback of one and the strict transform of the
other. For a principal divisor meeting the other divisor
properly, these are sums of vanishing orders on the normalized
branches of the latter.

We now compare the chosen sheet with the average of all
the sheets. Put $k=\deg_Z f_1$ and $A_i=dE_i-\pi^*\eta_i$.
Since $P_1$ misses the chosen sheet over the corner and
$\pi_*P_1=kL$, the projection formula gives
\[
 D_L\cdot P_1=D_L\cdot A_i=0,\qquad
 A_i\cdot A_j=-d(d-1)\delta_{ij},\qquad A_i\cdot P_1=-k.
\]
The pairing on $D_L^\perp$ is negative semidefinite.
Indeed, on the resolution the pullback of $D_L$ has square
$dL^2=0$ and positive intersection with an ample class.
Subtracting a suitable multiple of this pullback makes
any class in $D_L^\perp$ orthogonal to the ample class
without changing its square. Apply the Hodge index theorem
\cite[V, Th.~1.9]{Hart}. In particular the square of
$P_1-\frac{k}{d(d-1)}\sum_i A_i$ is nonpositive, giving
\begin{equation}\label{eff:hodge}
 P_1\cdot P_2=-P_1^2\ \ge\ \frac{Bk^2}{d(d-1)} .
\end{equation}

It remains to bound this intersection from above. All contacts
lie over $\Sigma$. On the inverse image of the torus the function
$f_2(y,Z)$ is regular, since $Z$ is integral there and the
coefficients of $f_2$ are Laurent polynomials in $y$. At the
generic points over $L$ the factors $f_1,f_2$ are coprime.
Thus on this open set
\[
                 \operatorname{div}(f_2)=P_2+E,
\]
where $E$ is effective and has no component in common with
$P_1$. Indeed $f_2$ vanishes at the generic point of every
component of $P_2$ and is a unit at those of $P_1$. For $t\in\Sigma$, the local intersection inequality
and the norm formula now give
\[
 \sum_{\pi(p)=(t,t^B)} i_p(P_1,P_2)
 \ \le\ \sum_{\beta\mid t}\ord_\beta(f_2)
 \ =\ \ord_t\Res_Z(f_1,f_2)
 \ \le\ \tfrac12\ord_t\Delta_0(y,y^B).
\]
Here $\beta$ runs over the points above $t$ on the normalization
of $P_1$. The resultant is the norm of $f_2$ in the product of
fields $\C(y)[Z]/(f_1)$, and each residue degree is one.
The last inequality follows from the discriminant formula for
a product in $\C[y^{\pm1}][Z]$. Summing over $t$ and using
\eqref{eff:hodge} proves the lemma.
\end{proof}

\subsection{Induction on the base dimension}

\begin{proof}[Proof of Theorem~\ref{eff:bert}]
We treat a single column $c$. The case $m=1$ follows from
\eqref{eff:pb} and inversion. Assume the theorem in dimension
$m-1$, where $m\ge2$, and take $d\ge2$. Set
\[
 H=D^{20m^3},\qquad
 \nu(c)>D^{C_m}=H^{4C_{m-1}+2m+10}.
\]

\smallskip
\noindent\emph{Choosing the two corners.}
The discriminant $\Delta$ of $P$ has exponent norms at most
$2dD$. Its support is strictly ordered by scalar product with
$c$. The weak inequalities expressing this order, together with
the signs of the coordinates of $c$, define a full-dimensional
pointed polyhedral cone containing $c$ in its interior.
Its extreme rays have primitive generators with entries bounded
by $R=m!(4D^2)^{m-1}$, by taking minors. Express $c$ as a
positive combination of independent generators. There must be
$m$ of them, since any smaller set admits a nonzero integral
normal of norm at most $m!R^{m-1}$, again by minors. Here and
below $m!R^{m-1}$ and $mD^2R$ are both at most $H$, as is
seen from $m!\le D^{m^2}$ and $4D^2\le D^4$.

Write $V$ for the matrix of these columns and put
\[
 w=|\det V|V^{-1}c,\qquad Q(\mathbf Y,Z)=P(\mathbf Y^V,Z).
\]
The column $w$ has positive integral entries. Since a relation
on $w$ becomes one on $c$ upon right multiplication by
$|\det V|V^{-1}$, we have
\[
 \nu(w)\ge \frac{\nu(c)}{m! R^{m-1}}\ge \frac{\nu(c)}{H}.
\]
For $1\le j\le d$ every base exponent of $Q(\mathbf Y^j,Z)$
has norm at most $mD^2R\le H$.
The discriminant of $Q$ is a monomial times a unit at the
origin and at the opposite corner. In fact the first and last
exponents in the ordering of $\Delta$ become coordinatewise
extremal, and the substitution is injective on exponents.
Irreducibility for $Q(t^w,Z)$ suffices, since $Vw=|\det V|c$ and a
factorization of $P(t^c,Z)$ persists under a power substitution.

\smallskip
\noindent\emph{A surface with a trivial local sheet.}
Permute the coordinates so that $w=(w',B)$ with $B=\|w\|_\infty$.
For each $1\le j\le d$ consider
\begin{equation}\label{eff:surfacepoly}
 P_j(y,z,Z)=Q(y^{jw'},z^j,Z).
\end{equation}
Each is irreducible over $\mathbb C(y,z)$. Indeed, over the
field $K=\mathbb C(z)$ apply Lemma~\ref{eff:descent} in
dimension $m-1$ to $Q(\mathbf U^j,z^j,Z)$ and the column $w'$.
Every nonsingular change in $\mathbf U$ preserves irreducibility
by \eqref{eff:pb} in dimension $m$, and
\[
 \nu(w')\ge\nu(w)>H^{4C_{m-1}+2m+9}>(2H)^{2C_{m-1}+4}.
\]
The discriminants of all the $P_j$ are still monomials times
units at the two corners, since each entry of $w'$ is positive.

The cover defined by $P_1$ is unramified on a small bidisc
about the origin with the axes deleted. Choose a monodromy orbit of
size $j\le d$. Its stabilizer in $\mathbb Z^2$ has index $j$
and thus contains $j\mathbb Z^2$. On taking $j$th powers in both
coordinates this orbit splits into trivial sheets, each of
which extends over the whole bidisc on the normalization
\cite[Exp.~XII, Th.~5.4]{SGA}. Fix this $j$. If $Q(t^w,Z)$
were reducible, so would be $P_j(y,y^B,Z)=Q(y^{jw},Z)$.
We will contradict Lemma~\ref{eff:surface} by counting contacts
in the original dimension $m$.

\smallskip
\noindent\emph{Counting contacts.}
Let $\Delta_j(\mathbf Y)$ be the discriminant of
$Q(\mathbf Y^j,Z)$ and $A_0$ its squarefree part, up to a
Laurent monomial. After removal of monomials, their total
degrees are at most $4mdH\le H^2$, by the discriminant formula
and additivity of coordinate widths. In particular
$\Delta_j(t^w)\ne0$ since $\nu(w)>H^2$. Every $t\in\Sigma$ from
Lemma~\ref{eff:surface} satisfies
\begin{equation}\label{eff:contact}
 A_0(t^w)=(D_w A_0)(t^w)=0,\qquad
 D_w=\sum_{i=1}^m w_iY_i\partial_{Y_i}.
\end{equation}
Indeed a simple zero of $A_0(t^w)$ would force the pullback
of $A_0$ to the surface to be smooth there and transverse to
the graph. Its zero set is precisely the support of the
discriminant of $P_j$, even if the pullback is not squarefree.

If $A_0$ is a unit there are no contacts. Otherwise the
two equations $A_0=D_w A_0=0$ have no common hypersurface
in the original torus. Any common irreducible factor $U$ would divide $D_wU$ by
squarefreeness. Since differentiation here does not enlarge the
Newton polytope, $D_wU$ would be a scalar multiple of $U$,
possibly zero. Two distinct exponents of $U$ would then have
the same weight, contrary to $\nu(w)>H^2$.

Write $g=\gcd(w_1,\ldots,w_m)$. Choose an LLL-reduced basis
$u_1,\ldots,u_{m-1}$ of $w^\perp\cap\Z^m$ and reorder it
by nondecreasing $L_i=\|u_i\|_\infty$. Since the covolume is
$\|w/g\|_2$, the reduced basis inequality
\cite[Proposition~1.6, (1.8)]{LLL} gives
\[
 L_1\ge\nu(w),\qquad
 \prod_{i=1}^{m-1}L_i\le
 2^{(m-1)(m-2)/4}\sqrt m\,B/g .
\]
The binomials $\mathbf Y^{u_i}-1$ cut out exactly the subtorus
parametrized by $t\mapsto t^w$, since the $u_i$ form a basis of
the saturated relation lattice. The intersection of this subtorus
with $A_0=0$ is finite, since distinct terms stay distinct by
$\nu(w)>H^2$.

The point of imposing \emph{both} equations in \eqref{eff:contact}
is that we can save at least one factor $L_1$ in B\'ezout's
bound. In fact their common zero set in the torus has dimension
at most $m-2$ and degree at most $H^4$, measured by projective
closure. Intersect successively with the $m-1$ binomials, of
degrees at most $mL_i$ after clearing monomials. At each step
a component contained in the next hypersurface is retained at
no cost. Otherwise its dimension drops and the sum of the
degrees of the resulting components is at most its degree
times $mL_i$. Along any chain of nonempty components at most
$m-2$ drops occur. For each specified set of drop indices,
the degrees therefore sum to at most $H^4$ times the product
of the corresponding $mL_i$. Summing over the sets and counting
the $g$ preimages of each point of the subtorus gives
\[
 |\Sigma|\le g\,2^{m-1} H^4 m^{m-2}
                   \prod_{i=2}^{m-1}L_i
        \le H^5 B/\nu(w).
\]
Finally $\Delta_j(t^w)$ has at most $(4dH+1)^m\le H^{2m}$
terms. At a nonzero point its order is smaller than the number
of terms, by the Vandermonde determinant in the exponents.
Consequently \eqref{eff:obstruction} implies
\[
 \frac{B}{d(d-1)}\le \frac{H^{2m+5}B}{2\nu(w)},
\]
contrary to $\nu(w)>H^{4C_{m-1}+2m+9}$.
\end{proof}

\section{Choosing a two-dimensional section and its cyclic covers}
\label{eff:liftsec}

Write $w=r+Bc$. The monomial map $(x,y)\mapsto x^r y^c$
takes the graph $y=x^B$ to the line parametrized by $x^w$.
We work on the source torus, since the map onto its image
can have a nontrivial finite kernel. We need a small remainder
$r$, and for every $q$ in Theorem~\ref{mx:th}
we need irreducibility after replacing $y$ by $x^{B\bmod q}Z^q$.
We first approximate the direction of $w$ and then vary $B$
in a short interval. The polynomial bound in
Theorem~\ref{eff:bert} allows us to avoid all the exceptional
directions simultaneously.

\begin{theorem}\label{eff:lift}
Fix $s\ge2$ and $\rho>0$. As $N\to\infty$ let
$w\in\mathbb Z^s$ satisfy $\|w\|_\infty=N^{1+o(1)}$ and
$\nu(w)\ge N^\rho$. Let $G$ be a Laurent polynomial over a
field $K$ of characteristic zero, of full affine rank $s$,
with exponent differences of sup norm at most $N^{o(1)}$.
Both $G$ and $K$ may vary with $N$.
Suppose that $G(\mathbf Y^L)$ is irreducible over $K$ for
every full-rank lattice $L\mathbb Z^s$ containing $w$. Put
\[
 \rho'=\min(\rho/2,1/(8s)),\qquad
 0<\gamma<\frac{\rho'}{100(C_s+1)},\qquad
 \delta=\frac{\gamma}{4s}.
\]
For all sufficiently large $N$ there are integral columns
$r,c$ and a positive integer $B$ satisfying
\begin{equation}\label{eff:approx}
 w=r+Bc,\quad
 1\le M=\|c\|_\infty\le N^\gamma,\quad
 B\sim\|w\|_\infty/M,\quad \|r\|_\infty\le B N^{-2\delta}.
\end{equation}
For $1\le q\le N^\delta$ let $a_q$ be the least nonnegative
residue of $B$ modulo $q$ and set $r_q=r+a_qc$.
Simultaneously for all these $q$,
\begin{equation}\label{eff:allcovers}
 \begin{gathered}
 \nu(r_q)\ge N^{\rho'},\qquad \|r_q\|_\infty\le2B N^{-2\delta},\\
 G(x^{r_q}Z^{qc})\ \text{is irreducible in }K(x)[Z^{\pm1}].
 \end{gathered}
\end{equation}
Here $x^{r_q}Z^{qc}$ denotes the column with entries
$x^{(r_q)_i}Z^{qc_i}$.
\end{theorem}

\begin{proof}
Let $A=\|w\|_\infty$. Simultaneous Dirichlet approximation to
$w/A$, with $\lfloor N^{\gamma/s}\rfloor$ subdivisions in each
coordinate, gives an integer $1\le M\le N^\gamma$ and an
integral column $c$ with
\[
 \|Mw/A-c\|_\infty\le2N^{-4\delta}.
\]
A coordinate of $w/A$ equals $\pm1$, so $\|c\|_\infty=M$.
Put $B_0=A/M\ge N^{1-\gamma+o(1)}$ and let $B$
range over the integers in $[B_0,B_0+N^{1-2\gamma-3\delta}]$.
Then $B\sim B_0$ and
\[
 \|w-Bc\|_\infty\le 2B_0 N^{-4\delta}+M N^{1-2\gamma-3\delta}
                 \le B N^{-2\delta}.
\]
Also $a_qM\le N^{\gamma+\delta}=o(BN^{-2\delta})$.

For a nonzero $v\in\mathbb Z^s$ of sup norm at most $N^{\rho'}$,
a relation $v^tr_q=0$ amounts to
\[
 v^tw=q\lfloor B/q\rfloor v^tc.
\]
Since $\rho'<\rho$, the left side is nonzero. Thus the
equation is impossible if $v^tc=0$, and otherwise determines $\lfloor B/q\rfloor$,
excluding at most $q$ integers $B$. In total we exclude
$O_s(N^{s\rho'+2\delta})$ integers. Since
$s\rho'+2\delta<1-2\gamma-3\delta$, one $B$ works for all
$q$. The columns
$r_q,c$ are independent, since a multiple of $c$ has an integral
relation of norm at most $M$.

Fix $q$ and multiply $G(\mathbf Y Z^{qc})$ by a monomial to
give it lowest $Z$-exponent zero and base exponents of norm
$N^{o(1)}$. Its $Z$-degree $d$ is positive by full rank and
is at most $N^{\gamma+\delta+o(1)}$. Make the polynomial monic
as after Theorem~\ref{eff:bert}. This multiplies the bound
on base exponents by at most $d$, so the new degree and exponent
norms are bounded by $D=\lceil N^{2\gamma}\rceil$. Both original
extreme coefficients survive at $\mathbf Y=x^{r_q}$, by the
bound for $\nu(r_q)$.

For any full-rank lattice $L\mathbb Z^s$ containing $r_q$, the
columns of $[L, qc]$ generate a lattice containing
$w=r_q+\lfloor B/q\rfloor qc$. A unimodular change of the
$s+1$ source variables replaces the columns by a basis of this
lattice and a zero column, by splitting the surjection onto the
lattice. Thus $G(\mathbf Y^L Z^{qc})$ is irreducible in the
Laurent ring over $K$. Its positive $Z$-width implies
irreducibility over $K(\mathbf Y)$ after the initial monomial
shift, and the monic transformation preserves this property.
In particular we may take $L\Z^s=d\Z^s+\Z r_q$. As
$2\gamma(2C_s+4)<\rho'$, we have
$\nu(r_q)\ge N^{\rho'}>(2D)^{2C_s+4}$ for large $N$.
Lemma~\ref{eff:descent} applied to the monic equation and the
column $r_q$ now gives \eqref{eff:allcovers} upon undoing
the change of variable.
\end{proof}

\section{Descent through intermediate tori}
\label{tw:sec}

Theorem~\ref{eff:lift} applies when the shortest relation on a
line $a$ has length at least a fixed positive power of
$\|a\|_\infty$. For Theorem~\ref{sp:main} this length may tend
to infinity arbitrarily slowly. We shall retain the shortest
relations, thereby placing the line in a smaller torus. To
exclude a factorization on that torus we can test it on a
\emph{different} line. We must choose this line so that the
required covers stay irreducible and every factor in the
putative splitting contributes a nontorsion root.

Fix a number field $K$. If the columns of $U$ form a basis of
a lattice $L$, we write $F_L$ for $F_U=F(\mathbf Y^U)$ whenever the
choice of basis is immaterial. Changing basis amounts to an
automorphism of the source torus. Inclusions of lattices of equal
rank induce isogenies. Removal of torsion factors commutes with
isogenies, since the inverse image of a torsion hypersurface is
a union of torsion hypersurfaces and the image of any such
hypersurface is again one. Under restriction to a smaller torus
a torsion binomial may also become a constant, possibly zero.
We use maximum norms for vectors and matrices unless specified
otherwise.

\subsection{The arithmetic input over a fixed field}

We use the common-zero theorem in the following form. If $P,Q$
are fixed coprime Laurent polynomials over $K$, then $P_a,Q_a$
have no common nontorsion root for large $\nu(a)$. Indeed, a
common geometric factor of $P,Q$ would bring with it its whole
Galois orbit. Thus the union of the conjugates of their common
zero set is defined over $\Q$ and has codimension at least two
if nonempty. Apply \cite[Theorem~1.2]{AAS} to integral equations
for this union.

Until the end of the proof of Theorem~\ref{tw:main} we fix an irreducible
$F\in K[\mathbf X^{\pm1}]$ of full affine rank $n\ge2$.
In particular $F$ has no geometric torsion factor, since
otherwise all its geometric factors would be conjugates of
one torsion binomial. Let $R$ be the primitive integral
representative of the squarefree part of
$\prod_{\sigma:K\hookrightarrow\C}\sigma F$. The geometric
factors of $F$ form one orbit over $K$, so the distinct
geometric factors in this product form one orbit over $\Q$.
Hence $R$ is irreducible over $\Q$. It has full affine rank
since $F$ divides it.

Write $a=g a_*$ with $g>0$ and $a_*$ primitive. Put
$N_*=\|a_*\|_\infty$. As $\nu(a)=\nu(a_*)\to\infty$, we have
$N_*\to\infty$. For a nontorsion root $\alpha$ of $F_a$,
$\alpha^g$ is a nontorsion root of $R_{a_*}$. By
Theorem~\ref{mv:main} it is simple and $h(\alpha^g)\ll_{K,F}1/N_*$.
In particular $\alpha$ is simple. Let $H$ be its irreducible
polynomial of degree $d$ over $K$ and put $L=K(\alpha)$.
Write $\operatorname{rd}(E)=|\operatorname{Disc}E|^{1/[E:\Q]}$
for the root discriminant. The tower formula gives
$\operatorname{rd}(L)\ge\operatorname{rd}(\Q(\alpha^g))$.
By \eqref{mx:relative} and Theorem~\ref{mv:main},
\begin{equation}\label{nf:lower}
 \begin{aligned}
 D_K(H)&\ge
 \frac{\log\mathrm N_{K/\Q}\mathfrak d_{L/K}}{[K:\Q]}
  =d\big(\log\operatorname{rd}(L)-\log\operatorname{rd}(K)\big)\\
 &\ge d\log N_*-O_{K,F}(d\log\log N_*).
 \end{aligned}
\end{equation}
Here $\mathfrak d_{L/K}$ is the relative discriminant ideal.
The change of norm in Theorem~\ref{mv:main} costs $O(d)$.
For $g\le(\log N_*)^4$ we may replace $N_*$ by
$\|a\|_\infty$ throughout \eqref{nf:lower}.

\subsection{A finite test for isogenies}

How far must one go up the power maps before all components
remain irreducible under further pullback? This question occurs
in Ritt's work on exponential sums \cite[\S8]{Ritt} and in
Gourin's study of substitutions by powers \cite{Gourin}.
See also van der Poorten \cite{vdP}. For diagonal substitutions
$x_j\mapsto x_j^{n_j}$, Schinzel \cite[\S2.3, Theorem~24]{Sch2}
proved the following when the support differences have rank
at least two. One may first factor at exponents $\nu_j\mid n_j$
whose least common multiple is bounded polynomially in the degree,
then substitute the remaining powers in the factors. His proof uses the action
of roots of unity on factors and divisibility of minors.

For an irreducible subvariety of a complex torus contained in
no translate of a proper subtorus, the components of a suitable
power pullback remain irreducible under all further power maps.
See Zilber \cite{Zilber} and, for semiabelian varieties,
Bays, Gavrilovich and Hils \cite[Theorem~1.1]{BGH}.
Here we need a single modulus for \emph{all} full-rank
sublattices, as well as control over the field of definition.
It suffices to bound the exponent of the group permuting the
components above one geometric factor.

Write $\mathcal N(J)$ for the Newton polytope of $J$, up to
translation, and $\operatorname{Vol}_{\Z}$ for $s!$ times
Euclidean volume in $\R^s$. Write $\Delta(\mathcal P)$ for
the lattice generated by the differences of vertices of a
lattice polytope $\mathcal P$.

\begin{lemma}\label{tw:kummer}
Let $J$ be an irreducible Laurent polynomial over $K$ of full
affine rank $s\ge2$ and total degree $D$ after removal of monomials.
Put $\mathcal P=\mathcal N(J)$ and let $e=d_2$ be the second
Smith invariant of $\Delta(\mathcal P)\subset\Z^s$. Then
\[
                 e^{s-1}\le\operatorname{Vol}_{\Z}(\mathcal P)
                         \le D^s .
\]
For every full-rank lattice $L\subset\Z^s$ the natural map
from the geometric components of $J_L$ to those of
$J_{L+e\Z^s}$ is a Galois-equivariant bijection.
\end{lemma}

\begin{proof}
The index $[\Z^s:\Delta(\mathcal P)]=d_1\cdots d_s$
is divisible by $d_2^{s-1}$ and divides the normalized volume
of every full-dimensional simplex with vertices among those
of $\mathcal P$.
Triangulating with these vertices proves the first inequality.
A monomial shift places $\mathcal P$ in $D$ times the standard
simplex, proving the second.

Let $P$ be a geometric factor of $J$. If there are $a$ such
factors, then $\mathcal P=a\mathcal N(P)$ up to translation,
since they are conjugate. For $m\ge1$ let $c$ be the number
of geometric components of $P_{mI_s}$. All pullbacks in this
proof are reduced, by \'etaleness.

The group $\mu_m^s$ acts transitively on these components.
Indeed, translate the lexicographically first exponent of
each orbit product to zero and scale its coefficient to one.
The result is invariant, hence has all its exponents in
$m\Z^s$. Two or more orbits would give a proper factorization
of $P$. It follows by the Newton polytope
product formula that the polytope of any component is
$(m/c)\mathcal N(P)$ up to translation.

Let $H\subset\mu_m^s$ be the stabilizer of one component.
All support differences of its equation belong to the lattice
\[
 \Lambda=\{v\in\Z^s:\omega^v=1\ \text{for all }\omega\in H\},
 \qquad [\Z^s:\Lambda]=|H|=m^s/c,
\]
by the perfect pairing of $\mu_m^s$ with $(\Z/m\Z)^s$.
The quotient $A=\Lambda/m\Z^s$ is the character group of
$\mu_m^s/H$. It has order $c$. Write $q$ for its exponent,
which divides $m$, and choose an element of $A$ of order $q$.
It has the form $(m/q)w\bmod m$ with $w\in\Z^s$.

The homothety of Newton polytopes gives
$(m/c)\Delta(\mathcal N(P))\subset\Lambda$. Since
$\Delta(\mathcal P)=a\Delta(\mathcal N(P))$, the same inclusion
holds with $\mathcal P$ in place of $\mathcal N(P)$. For
$v\in\Delta(\mathcal P)$ we therefore have
\[
       \frac{m}{q}v=\frac{c}{q}\,\frac{m}{c}v
          \ \in\ \left\langle\frac{m}{q}w\right\rangle
                     \pmod {m\Z^s},
\]
because the quotient of $A$ by the indicated cyclic subgroup
has order $c/q$. Cancelling $m/q$ shows that the image of
$\Delta(\mathcal P)$ modulo $q$ is cyclic. In Smith coordinates
this image is a product of cyclic groups of orders
$q/\gcd(q,d_i)$, each dividing the preceding one. Cyclicity
forces the second order to be one. Thus $q\mid d_2$.

The deck quotient $\mu_m^s/H$ has the same exponent as its
character group. Since the deck group is abelian and acts
transitively above $P$, the stabilizer $H$ is the same at every
component above $P$. It follows that every $e$th power fixes
all these components, for every geometric factor $P$.

Choose $m$ with $m\Z^s\subset L$ and identify $\mu_m^s$ with
$\Z^s/m\Z^s$ using a primitive $m$th root of unity.
The components of $J_L$ correspond to the orbits of
$L/m\Z^s$ on the components of $J_{mI_s}$. Indeed for a basis
matrix $U$ of $L$ this subgroup is the kernel of the isogeny
with matrix $mU^{-1}$. In the orbit-product argument the
invariant monomials now have exponents in
$(mU^{-1})^t\Z^s$, as follows from Smith normal form.
Adjoining $e\Z^s$ to $L$ leaves the orbits unchanged.
The comparison is Galois-equivariant because the maps of
tori are defined over $\Q$.
\end{proof}

The same conclusion holds for every multiple of $e$. In
particular, one may use the largest integer whose $(s-1)$st
power divides the gcd of the nonzero normalized volumes of
vertex simplices. The two choices can differ even for a
rectangle. For $[0,2]\times[0,2]$ they give $2$ and $4$,
respectively.

\subsection{The contribution of torsion factors}

The width of $J$ in a real direction $z$ is the range of the
functional $v\mapsto v^tz$ on $\mathcal N(J)$, that is, its
maximum minus its minimum. Widths add under multiplication.
We first bound the loss of width on removing torsion factors.
We then count the torsion roots acquired on passing from a
subtorus to a line in it.

For a minimal vanishing sum of at most $t$ roots of unity with nonzero
coefficients in $K$, the orders of their ratios divide a common
integer $l=l(K,t)$. Over $\Q$ one may take the product of the
primes at most $t$, by Mann's theorem \cite[Theorem~1]{Mann}. To see the
general assertion, choose $b$ such that
$K_0=K\cap\Q(\mu_\infty)\subset\Q(\mu_b)$. A basis of $K/K_0$
remains independent over $\Q(\mu_\infty)$ by linear disjointness.
Expand the coefficients in this basis and their coordinates as
rational combinations of $b$th roots of unity. Each basis coordinate
now gives a rational relation of length at most $bt$. Partition
each into minimal relations, joining two original indices when
they occur in a common part. The graph is connected, since
each component would otherwise give a proper vanishing subsum
in every basis coordinate. Mann's theorem along the edges gives
$l=b\prod_{\ell\le bt,\ \ell\ {\rm prime}}\ell$.

\begin{lemma}\label{tw:rank}
Let $U$ vary among integral $n\times r$ matrices with $r\ge1$
independent columns and $\nu(U)\to\infty$.
Then $F_U^\circ$ eventually has affine rank $r$. In any real
direction $z$ the width lost on removing the torsion factors is
$O_{F,K}(\|Uz\|_\infty/\nu(U))$. In particular, for a column $a$
with $\nu(a)\to\infty$, the degree after removal of monomials
and torsion factors is comparable to $\|a\|_\infty$.
\end{lemma}

\begin{proof}
Write $F=\sum_{j=1}^t c_j\mathbf X^{u_j}$. All projected exponents
$U^tu_j$ are eventually distinct. For each geometric torsion
factor $\mathbf Y^e-\zeta$, group the terms by their exponents
modulo $\Z e$. On $\mathbf Y^e=\zeta$ the sum in each class
vanishes. After division by a common monomial, partition that
sum into minimal vanishing subsums. Every difference $u$ of
original exponents in one subsum satisfies $U^t u=b e$ and
$\zeta^{lb}=1$.

The differences so obtained span rank at least two. Otherwise,
at the image of a torsion point of $\mathbf Y^e=\zeta$, fix the
value of the primitive character spanning the differences. Each
subsum then vanishes identically on the resulting torsion
hypersurface of the original torus, impossible for $F$.

Choose two independent differences $u,v$ with $U^t u=b e$ and
$U^t v=c e$. Both $b,c$ are nonzero. For a given pair, $e$
is determined up to sign and there are at most $l\gcd(b,c)$
possibilities for $\zeta$. Each factor has multiplicity at
most $t-1$, by restricting to a one-parameter subgroup transverse
to it on which the exponents remain distinct and applying the
Vandermonde determinant at a nonzero root. Now
\[
 \frac{\gcd(b,c)}{\max(|b|,|c|)}\ll_F\frac1{\nu(U)},
 \qquad
 |e^t z|\ll_F\frac{\|Uz\|_\infty}{\max(|b|,|c|)} .
\]
The first bound uses the nonzero relation $(cu-bv)/\gcd(b,c)$
on $U$. If $\nu(U)=\infty$, such a pair cannot exist.
Sum the widths over the finitely many pairs and use that the
original width is $\gg_F\|Uz\|_\infty$ by full rank.
\end{proof}

\begin{lemma}\label{tw:detect}
Let $J$ be a nonzero Laurent polynomial over $K$ of at most
$t$ terms in $r\ge2$ variables, with all support differences
of norm at most $R\ge2$. For $d\in\Z^r$ with $\nu(d)>R$,
$J^\circ(T^d)$ has at most
\[
                     O_{K,t,r}(R^2\|d\|_\infty/\nu(d))
\]
torsion roots, counted with multiplicities.
\end{lemma}

\begin{proof}
At a torsion point of $J^\circ=0$ partition the terms of $J$
into minimal vanishing subsums as above. If their differences
span just one primitive direction $e$, then $J$ vanishes on the
torsion hypersurface through the point with character $e$. Let
$b$ be its multiplicity in $J$. Apply $(X_i\partial_{X_i})^b$
with $e_i\ne0$. On the hypersurface the result is
$b!(e_i\zeta)^b J/(\mathbf X^e-\zeta)^b$, restricted after
cancelling, where $\zeta$ is the value of $\mathbf X^e$.
It is generically nonzero but vanishes at our point because
$J^\circ$ vanishes there. Its support before restriction is
contained in that of $J$. A second partition must give a
difference independent of $e$, since otherwise the derivative
would vanish on the whole hypersurface.

The same integer $l=l(K,t)$ works for the derivative, whose
coefficients still lie in $K$. Thus at a point $\xi^d$ with
$\xi$ a root of unity we have two independent differences
$u,v$ such that the order of $\xi$ divides
$l\gcd(u^td,v^td)$. Both scalar products are nonzero.
The relation $(v^td)u-(u^td)v$ divided by their gcd has norm
at least $\nu(d)$, so that
\[
 \gcd(u^td,v^td)\le 2rR^2\|d\|_\infty/\nu(d).
\]
There are at most $t^4$ pairs, and the multiplicities in
$J(T^d)$ are at most $t-1$ by the Vandermonde argument.
\end{proof}

\subsection{A line in an intermediate torus}

The polynomial $F$ is fixed, but its restriction to the
intermediate torus varies. We shall use $F$ for the arithmetic
estimates and the restriction for the irreducibility of the
cyclic covers.

\begin{lemma}\label{tw:line}
Let $a=Vw$, where the columns of $V$ form a basis of a saturated
rank-$s$ sublattice of $\Z^n$, $s\ge2$. Put
$g=\gcd(a_i)$, $a_*=a/g$ and $N_*=\|a_*\|_\infty$.
Suppose $\nu(a)\to\infty$, $\|V\|_\infty\le N_*^{o(1)}$
and $\nu(w)\ge N_*^\rho$ for some fixed $\rho>0$.
If $G=F_V^\circ$ remains irreducible over $K$ under every
full-rank lattice in $\Z^s$ containing $w$, then
$F(T^a)^\circ$ is eventually irreducible over $K$.
\end{lemma}

\begin{proof}
\emph{Small common divisors.}
First take $g\le(\log N_*)^4$ and put $N=\|a\|_\infty$.
Thus $N=N_*^{1+o(1)}$. Since $\nu(V)\ge\nu(a)$,
Lemma~\ref{tw:rank} gives full rank of $G$. Its exponent
differences have size $N^{o(1)}$ by additivity of coordinate
widths in a product. A nonzero maximal minor of $V$ gives a
rational left inverse of size $N^{o(1)}$, whence
$\|w\|_\infty=N^{1+o(1)}$. Apply Theorem~\ref{eff:lift}
with $\rho/2$ in place of $\rho$, obtaining $r,c,B,\delta$.

Set $J(x,y)=F(x^{Vr}y^{Vc})$ and let $J_0$ be the primitive
part of $G(x^r y^c)$ in $y$ over $K[x^{\pm1}]$. Remove
monomial factors so that both are polynomials divisible by
neither variable. Then $J_0$ divides $J$ in $K[x,y]$.
For $1\le q\le N^\delta$ the polynomial
\[
                   J_0(x,x^{a_q}z^q)
\]
is irreducible in $K[x^{\pm1},z^{\pm1}]$. Indeed this holds
over $K(x)$ by \eqref{eff:allcovers}, since $r_q=r+a_qc$.
The substitution preserves primitivity, multiplying each
coefficient of $y^i$ by a Laurent unit $x^{a_q i}$ at the
distinct power $z^{qi}$.

We claim that
\[
                     J_0(T,T^B)^\circ=F_a^\circ
\]
up to units. No factor vanishes identically on the line, since
the exponents of $F_a$ are distinct. The torsion factors
removed from $F_V$ specialize to torsion factors or units.
If the content removed from $G(x^r y^c)$ had a nontorsion
root $\beta\ne0$, then $F(\beta^{Vr}y^{Vc})$ would vanish
identically in $y$. The weight $Vc\ne0$ partitions the terms
of $F$ into at least two classes by full rank. At $y=\beta^B$
each class would give a proper vanishing subsum of $F$ at
$\beta^a$. Every such subsum is coprime to $F$. Otherwise additivity
of widths would make the quotient a monomial times a scalar,
which preserves the number of terms. There are only
finitely many subsums, so the common-zero theorem excludes
this for large $\nu(a)$.

Put $n_0=\deg_y J_0$ and $L=\max(1,\deg_x J)$. By
\eqref{eff:approx}, $L\le B N^{-\delta}$ eventually, and
$h_1(J)=O_{K,F}(1)$. We claim that $n_0 B\asymp_F N$.
Indeed $B\deg_y J$ is at most the width of $F_a$ plus $L$,
since all terms remain distinct. This gives $n_0B\ll_F N$,
as $B\le N^{1+o(1)}$ and $L=o(N)$. Conversely the width of
$F_a^\circ$ is $\gg_F N$ by Lemma~\ref{tw:rank} and at most
$n_0B+L$ by the claim.

If $F_a^\circ$ splits, it has an irreducible factor $H$ of
degree $d\le(n_0B+L)/2$ dividing $J_0(T,T^B)$, with $H(0)\ne0$
after removing monomials. By \eqref{nf:lower},
\[
                    D_K(H)\ge (1-o(1))d\log(n_0B).
\]
Apply Theorem~\ref{mx:th} to $J,J_0$ with size $n_0B$ and
$\sigma=\delta/2$. Indeed $L\le B(n_0B)^{-\sigma}$ and
$(n_0B)^{\sigma/1000}\le N^\delta$ eventually. The conclusion
$d\sim n_0B$ contradicts the choice of $H$.

\smallskip
\noindent\emph{Removing the common divisor.}
For arbitrary $g$, the vector $w_*=w/g$ is integral by
saturation. Each full-rank lattice containing $t w_*$ for
$t\mid g$ also contains $w$, and $\nu(tw_*)=\nu(w)$.
The preceding argument therefore applies to $t a_*$ for every
divisor $t\le(\log N_*)^4$ of $g$, since we may choose any
sequence of such divisors. As removing torsion commutes with
power substitutions, this proves that
\[
         f(T^t)\ \text{is irreducible},\qquad f(T)=F_{a_*}^\circ ,
\]
for all these $t$, including $1$. Take $f$ with nonzero
constant term. For a root $\alpha$ of $f$,
$[K(\alpha):\Q]\ll_{K,F}N_*$ and $h(\alpha)\ll_{K,F}1/N_*$.

By the tower law $f(T^g)$ is reducible if and only if
$T^g-\alpha$ is reducible over $K(\alpha)$. By the binomial
criterion \cite[Ch.~VI, Theorem~9.1]{Lang}, reducibility
would imply either $4\mid g$ and $\alpha\in-4K(\alpha)^4$,
or $\alpha=\beta^\ell$ for a prime $\ell\mid g$ and
$\beta\in K(\alpha)$. In the first case, writing $\alpha=-4z^4$, we have
\[
 T^4-\alpha=(T^2+2zT+2z^2)(T^2-2zT+2z^2),
\]
contrary to irreducibility for $t=4$. In the second case,
\[
 [\Q(\beta):\Q]h(\beta)
 \le [K(\alpha):\Q]h(\alpha)/\ell\ll_{K,F}1/\ell .
\]
Since $\beta$ is nontorsion and has degree $O_{K,F}(N_*)$,
Dobrowolski's bound \cite[Theorem~1]{Dob} gives
$\ell\ll_{K,F}(\log N_*)^3$. Here we use Northcott's theorem
in bounded degree and $[\Q(\beta):\Q]h(\beta)\ge\log2$ for
nonintegral $\beta$. Thus $t=\ell$ is among the divisors
already treated, again a contradiction.
\end{proof}

\subsection{The induction on rank}

\begin{theorem}\label{tw:main}
Suppose $\nu(a)\to\infty$ and $F$ remains irreducible over $K$
under every full-rank lattice containing $a$. Then eventually
$F_L^\circ$ is irreducible over $K$ for every positive-rank
lattice $L\subset\Z^n$ containing $a$.
\end{theorem}

\begin{proof}
We argue by descending induction on $r=\operatorname{rank}L$.
The case $r=n$ is the hypothesis, since no isogeny introduces
torsion factors. Suppose $r<n$ and choose an infinite sequence
of failures in rank $r$. The induction hypothesis holds
simultaneously for all lattices of larger rank on this sequence,
after discarding finitely many indices.

\paragraph{The intermediate lattice.}
Let $T$ be the saturation of $L$ and $M$ its covolume.
The integral normal lattice $T^\perp\cap\Z^n$ has the same
covolume. Indeed, the Hodge star sends the primitive exterior
product of a basis of $T$ to that of a basis of the normal
lattice, up to sign. Every nonzero normal has length at least
$\nu(a)$ since $a\in T$, so $M\to\infty$.
After passage to a subsequence its successive minima have the
form $M^{\theta_j+o(1)}$, where
$0\le\theta_1\le\cdots\le\theta_{n-r}$ and
$\sum_j\theta_j=1$ by Minkowski's second theorem.
Take independent normal rows realizing these minima and let
$S\subset\Z^n$ be the common kernel of those with $\theta_j=0$.
For an empty set of rows take $S=\Z^n$. Then
\[
 T\subset S,\qquad s=\operatorname{rank}S>r,\qquad
 \operatorname{covol}(S)\le M^{o(1)} .
\]
The last inequality follows by the same duality, since saturating
the lattice of short rows can only decrease its covolume.

Choose a basis matrix $V$ of $S$ of size $M^{o(1)}$.
Here we use the elementary fact that an integral lattice of
covolume $A$ has a basis of size $O_n(A)$. Indeed independent
vectors realizing the successive minima each have size $O_n(A)$
and span a sublattice of bounded index, so passage to a basis
costs a bounded factor by Hermite normal form.
An integral left inverse of $V$ of size $M^{o(1)}$ is obtained
by combining adjugates with B\'ezout coefficients for its maximal
minors, whose gcd is one. The coefficients are of polynomial
size in the minors by iterating the two-integer identity in
fixed dimension.

Write $a=Vb$. By induction, $G=F_V^\circ$ remains irreducible
under every full-rank lattice in $\Z^s$ containing $b$. Indeed
the corresponding lattice in $S$ has rank $s$ and contains
$a$, and removal of torsion factors commutes with isogenies.
Also $G$ has full rank by Lemma~\ref{tw:rank}.
If $U=VW$ is a basis matrix for any finite-index sublattice
of $T$, then for some fixed $0<\tau<1$
\begin{equation}\label{tw:long}
                          \nu(W)\ge M^\tau .
\end{equation}
Every nonzero relation on $W$ lifts by the integral left inverse
of $V$ to a normal on $T$ whose restriction to $S$ is nonzero.
This normal lies outside the span of the short rows, so has
length at least the first minimum with positive limiting exponent.
The lifting costs at most $M^{o(1)}$, so any smaller positive
exponent $\tau$ suffices in \eqref{tw:long}.

For $r=1$, write $T=\Z u$ with $u$ primitive and $L=\Z(tu)$
with $t>0$. Then $\|u\|_\infty\asymp_n M$. Write $tu=Vw$.
Since $b$ is a multiple of $w$, the compatibility condition
of Lemma~\ref{tw:line} holds for $w$. By \eqref{tw:long} we
have $\nu(w)\ge M^\tau\ge\|u\|_\infty^\tau$, since
$M=\|u\|_2$. Also $\nu(tu)=\nu(a)$. The lemma
therefore applies even for arbitrarily large $t$.

\paragraph{Reduction to bounded index.}
Let $r\ge2$. We can arrange that the failing lattice has a
basis matrix $U$ of size $M^{O(1)}$. Indeed $T$ has such
a basis. By Lemma~\ref{tw:rank}, $F_T^\circ$ has full rank, and in
this basis its degree is $M^{O(1)}$. If it is reducible, use
$T$ itself. Otherwise Lemma~\ref{tw:kummer}
transfers the failure on $L$ to $L+e'T$ for an
$e'\le M^{O(1)}$, since the comparison preserves the Galois
orbits of components. This lattice still contains $a$ and has
index at most $(e')^r$ in $T$, hence covolume $M^{O(1)}$.

Fix such a matrix $U=VW$ and write $a=Ud_0$, so $b=Wd_0$.
Then $\|W\|_\infty\le M^{O(1)}$. Since $\deg G\le M^{o(1)}$
by additivity of widths, Lemma~\ref{tw:kummer} gives an
$e\le M^{o(1)}$ such that every full-rank lattice containing
any $b'\equiv b\bmod e$ preserves irreducibility of $G$.
Indeed adjoining $e\Z^s$ to that lattice puts $b$ in it.

\paragraph{Choosing a line.}
We seek a column $d\equiv d_0\bmod e$ for which $Wd$ has no
short relation and on which every nonunit factor of $F_U^\circ$
contributes a nontorsion root. Choose $A>1$ so that $M^A$
bounds the sizes of $U,W$ and the support differences of $F_U$.
Set
\[
                    H=M^{4rA},\qquad Z=H^{r+1}.
\]
Within the box $[-Z,Z]^r$ we can find $d\equiv d_0\bmod e$
such that
\begin{equation}\label{tw:test}
     \nu(d)>H,\qquad
     |v^td|>Z/\sqrt H
       \quad(0\ne v\in\Z^r,\ \|v\|_\infty\le M^A).
\end{equation}
Indeed, each of $O(H^r)$ forbidden hyperplanes contains at most
a proportion $O(e/Z)$ of the grid, by fixing all but one
coordinate. By the same count, each of $O(M^{rA})$ forbidden
strips costs $O(e/Z+1/\sqrt H)$. The total excluded proportion
tends to zero.

We now have $\nu(Wd)\ge M^\tau$. Otherwise a
shorter relation $u$ on $Wd$ would give a relation
$W^tu$ on $d$, nonzero by \eqref{tw:long} and of size at most
$sM^{A+\tau}<H$. Put $a'=Ud=V(Wd)$.
Then
\begin{equation}\label{var:transfer}
                 \nu(a')\ge\min\{\nu(a),M^{\tau/2}\}
\end{equation}
eventually. Indeed, a shorter relation restricts nontrivially
to $V$ since $a$ lies in its image. It would give a relation on
$Wd$ of size at most $M^{\tau/2+o(1)}$.

Let $N_*'$ be the norm of the primitive part of $a'$. We have
\[
                  M^{\tau-o(1)}\le N_*'\le M^{O(1)} .
\]
The upper bound follows from the sizes of $U,d$. For the lower
bound, the integral left inverse of $V$ takes the primitive
part of $a'$ to that of $Wd$, since $V$ preserves the gcd of
the coordinates. The latter primitive vector has norm at least
$\nu(Wd)$, by taking a relation on two coordinates.
Thus $\|V\|_\infty\le (N_*')^{o(1)}$ and
$\nu(Wd)\ge (N_*')^\rho$ for some fixed $\rho>0$.
Since $Wd\equiv b\bmod e$, Lemma~\ref{tw:line} gives
irreducibility of $F_{a'}^\circ$.

Every nonunit factor of $F_U^\circ$ has support differences
of size at most $M^A$ by additivity of coordinate widths.
By \eqref{tw:test} its terms stay distinct on the line $d$
and its width there exceeds $Z/\sqrt H$. Yet
Lemma~\ref{tw:detect} applied to the sparse polynomial $F_U$
bounds the entire torsion contribution in $F_U^\circ(T^d)$ by
\[
                         O_{K,F}(ZM^{2A}/H)=o(Z/\sqrt H).
\]
Thus every nonunit factor contributes a nontorsion root.
A proper factorization would contradict the irreducibility
of $F_{a'}^\circ$, since the torsion factors removed from $F_U$
specialize to units or torsion factors. This completes the induction.
\end{proof}

\subsection{The finite list of isogenies}

\begin{proof}[Proof of Theorem~\ref{sp:main}]
Suppose $F$ has full rank $n\ge2$.
Take $e$ from Lemma~\ref{tw:kummer} and fix one basis matrix $U$
for each of the finitely many lattices \eqref{intro:lattice}.
Write $a=Ub$. Every full-rank lattice $L$ containing $b$
satisfies $UL+e\Z^n=U\Z^n$. By the Galois-equivariant
bijection of Lemma~\ref{tw:kummer} applied to $UL$, the
components above the geometric factors of each $K$-irreducible
factor $J$ of $F_U$ still form a single Galois orbit. The
pullback is reduced by \'etaleness, so $J$ stays irreducible
on $L$. Each $J$ has full rank.
Indeed, all geometric factors of an isogeny pullback of $F$ have
the same Newton polytope up to translation, by conjugacy on the
base and transitivity of the deck group above each component.
Their Minkowski sum has full dimension.

As $\nu(a)\to\infty$, also $\nu(b)\to\infty$ by the adjugate
identity and finiteness of the list. Apply Theorem~\ref{tw:main}
to each $J$ and the rank-one lattice $\Z b$. The common-zero theorem
excludes common nontorsion roots of distinct specialized factors
for large $\nu(b)$. This proves the theorem in full rank $n\ge2$.

For $n=1$, let $f(X)\in K[X]$ be monic and irreducible with nonzero
constant term and nontorsion root $\alpha$. Put $E=K(\alpha)$.
If $\beta^g=\alpha$, $g\ge1$, and $d=[E(\beta):E]$, then
$z=\mathrm N_{E(\beta)/E}\beta$ satisfies $z^g=\alpha^d$.
Hence $h(z)=d h(\alpha)/g$, bounded below by a positive
constant by Northcott's theorem in $E$. Thus $d\gg_{K,f} g$.
This bounds the number of irreducible factors of $f(T^g)$
uniformly in $g$, since one may conjugate any root to a $g$th
root of $\alpha$.

Choose $m$ attaining the maximum number of factors. Every
irreducible factor of $f(T^m)$ stays irreducible under every
power substitution, by maximality. For any $g\ge1$ put
$b=\gcd(g,m)$. Each monic irreducible factor $A(T)$ of
$f(T^g)$ gives a divisor $A(T^{m/b})$ of $f(T^{gm/b})$.
Every irreducible factor of the latter belongs to $K[T^{g/b}]$,
so $A(T^{m/b})$ does also. As $\gcd(m/b,g/b)=1$ we obtain
$A(T)\in K[T^{g/b}]$. Writing $A(T)=B(T^{g/b})$, we see that
$B$ is irreducible and divides $f(T^b)$, since the full
factorization of $f(T^g)$ lies in $K[T^{g/b}]$. Hence the
factorization at $b$ specializes irreducibly at $g$. The
divisors of $m$ give a finite list. Inversion treats negative
powers, and we exclude the origin.

Finally, if the affine rank of $F$ is $s<n$, take a basis of the
saturation of the support differences and extend it to a
unimodular matrix of rows $W$. Up to a monomial the equation
is an irreducible polynomial of full rank in the first $s$
of these characters. Apply the result to the first $s$ entries
of $Wa$, extend each matrix on its list by an identity block
and compose on the left with $W^{-1}$. The exceptional
hyperplanes pull back to proper hyperplanes and adjoining
unused variables preserves irreducibility.
\end{proof}

\end{document}